\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Decision-Optimal Conformal Prediction Sets under Group-, Label-, and Localized-Conditional Guarantees},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ind}{\mathbf{1}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calY}{\mathcal{Y}}
\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\OPD}{\texorpdfstring{\textup{\textsf{OPD-Mix-ROCP}}}{OPD-Mix-ROCP}}
\newcommand{\MixROCP}{\texorpdfstring{\textup{\textsf{Mix-ROCP}}}{Mix-ROCP}}
\newcommand{\LPcal}{\texorpdfstring{\textup{\textsf{LP-cal}}}{LP-cal}}
\newcommand{\ROCP}{\texorpdfstring{\textup{\textsf{ROCP}}}{ROCP}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/group-rocp-lean}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\pospart}[1]{\bigl(#1\bigr)_{+}}

\title[Group- and Label-Conditional Decision-Optimal Conformal Prediction]{Decision-Optimal Conformal Prediction Sets under\\ Group-, Label-, and Localized-Conditional Guarantees}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{30 November 2026}


\begin{document}

\begin{abstract}
We study a finite-feature-space version of the SolveAll open problem \emph{Decision-Optimal Prediction Sets with Group/Label-Conditional Guarantees}, posed for a general feature space as future work in Section~6 of Wang and Dobriban (ICML~2026 Oral, PMLR~v306; \code{arXiv:2602.00989}). For a finite nonempty outcome space $\calY$, a finite nonempty action space $\calA$, a finite feature space $\calX$, and a nonnegative loss $\ell : \calA \times \calY \to [0,\infty)$, the robust in-set decision loss $L_S(a; \alpha) := \sup_{Q : Q(S) \ge 1-\alpha} \E_{Y \sim Q}[\ell(a, Y)]$ induces the optimal risk $R(S; \alpha) := \min_{a \in \calA} L_S(a; \alpha)$. Extending risk-optimal conformal prediction (\ROCP) from marginal coverage to arbitrary overlapping covariate groups $\calG \subseteq 2^{\calX}$, overlapping label subsets $\calH \subseteq 2^{\calY}$, joint cells $g \times h$, and fixed-centre nonnegative localization kernels confronts three structural obstacles: non-nestedness of optimal \ROCP\ sets in dual multipliers, breakdown of Wang and Dobriban's one-dimensional $V_x(t)$ characterization under label constraints $\calH$, and strict deterministic duality gaps on atomic feature laws.

Unifying all subgroup, label, joint, and localized constraints through $M \ge 1$ nonnegative weights $w_m : \calX \times \calY \to [0, 1]$ with heterogeneous targets $\alpha_m \in (0, 1)$, and treating both the local-coverage set-design risk $r_{\mathrm{loc}}(x, S) := R(S; 1 - P(Y \in S \mid X = x))$ and the fixed pointwise group-minimax risk $r_{\mathrm{fix}}(x, S) := R(S; \alpha_{\mathrm{eff}}(x))$ simultaneously, we establish five main results:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Exact sublevel-set dominance and population strong LP duality:} Every nonempty subset $S \subseteq \calY$ is weakly dominated simultaneously in decision risk and in every weighted coverage functional by a canonical loss sublevel anchor $k = (a, y_0) \in \calK := \calA \times \calY$, reducing the unrestricted population optimum $\OPT_{\mathrm{all}}(\alpha)$ over $2^{|\calY|}-1$ subsets to $|\calK| = |\calA|\cdot|\calY|$ anchors with zero optimality loss. Finite-dimensional open convex separation proves strong LP duality $\OPT_{\mathrm{rand}}(\alpha) = \max_{\nu \ge 0} \Phi(\nu)$, an explicit Slater dual box $\nu_m^* \le M_{\min}/(\alpha_m \mu_m)$, and one-line mixture-padding sensitivity $\OPT_{\mathrm{rand}}((1-\eta)\alpha) \le \OPT_{\mathrm{rand}}(\alpha) + \eta(M_{\min} - \OPT_{\mathrm{rand}}(\alpha))$.
  \item \emph{Exact distribution-free group- and label-conditional finite-sample coverage:} Via unconditional orbit-averaging over finite permutations, weighted \MixROCP\ (raw $C_{\mathrm{Mix}}$ and sublevel-closed $\widetilde{C}_{\mathrm{Mix}}$) achieves simultaneous exact finite-sample guarantees $\Prob(Y \in C \mid X \in g) \ge 1 - \alpha_g$ ($\forall g \in \calG$) and $\Prob(Y \in C \mid Y \in h) \ge 1 - \tilde\alpha_h$ ($\forall h \in \calH$) under any exchangeable calibration-plus-test law ($n \ge 0$), arbitrary score ties, and arbitrary model misspecification.
  \item \emph{End-to-end LP-free \OPD\ with explicit $|\calX|$-free parametric excess risk:} Combining a two-sided pilot Slater-box estimator ($m_0$ samples), single-pass coordinate-wise projected online gradient descent ($T$ samples), factor-$1$ total-variation perturbation transfer (for an estimator $\hat f$ with mean TV error $\varepsilon_{\mathrm{est}}$), and sublevel-closed weighted \MixROCP\ ($n$ calibration samples, grid resolution $L$), \OPD\ guarantees exact finite-sample coverage, exact nonempty loss sublevel-set output, polynomial computational complexity, and a non-asymptotic high-probability excess-risk bound over $\OPT_{\mathrm{all}}(\alpha)$ scaling as $O(T^{-1/2} + n^{-1/2} + L^{-1} + \varepsilon_{\mathrm{est}})$ (constants polynomial in $M$, $M_{\max}$, $1/\delta_{1,2}$, $1/(\alpha_m \mu_m)$, $1/(\alpha_m \hat\mu_m)$) at failure probability $\delta_0 + \delta_1 + \delta_2$ (with pilot failure probability $\delta_0 = O(m_0^{-1})$), with zero dependence on $|\calX|$ and zero padding hyperparameter.
  \item \emph{Companion weighted \LPcal\ structural theory:} We establish five-line complementary-slackness weighted coverage, an unconditional zero-overhead calibration fast-path event $\calE_{\mathrm{cal}}$, and a covariate-only sublevel-set preservation theorem proving that for arbitrary overlapping covariate groups or nonnegative localization kernels ($\calH = \emptyset$), under either minimum-$\ell_2$-norm or lexicographic dual tie-breaking, \LPcal\ always outputs an exact nonempty loss sublevel set, found with $\le \lceil \log_2 |\calY| \rceil$ tie-broken dual solves.
  \item \emph{Structural sharpness witnesses:} Five explicit finite obstructions certify non-nestedness of \ROCP\ sets, atomic deterministic duality gaps, necessity of nonnegative weights in \LPcal, boundary $\alpha_m = 0$ Slater dual-norm blowup, and raw \MixROCP\ non-sublevelness under $\calH \neq \emptyset$.
\end{enumerate}
The main conclusions of the five pillars are formalized in Lean~4.27.0 (\code{Proof.lean}, master theorem \code{SolveAll.\allowbreak Group\allowbreak Label\allowbreak Conditional\allowbreak ROCP}; axioms \code{[propext, Classical.choice, Quot.sound]}) for finite $\calX$ and finite randomization spaces, pillar~(4) assuming a tie-broken dual maximizer exists; the computational statements, the uniqueness in Proposition~\ref{prop:w2}, and the attainment in Proposition~\ref{prop:w7} are not formalized (scope: Section~\ref{sec:lean}). General measurable $\calX$ is only sketched (Remark~\ref{rem:exp-tails}), not proved or formalized.
\end{abstract}

\maketitle

\section{Introduction, Problem Formulation, and Overview}\label{sec:intro}

Conformal prediction converts point predictors or conditional probability estimators into distribution-free prediction sets $C(X) \subseteq \calY$ with finite-sample coverage guarantees under exchangeability~\cite{VovkGammermanShafer2005}. When prediction sets are consumed by a downstream risk-averse decision maker selecting an action $a \in \calA$ under a nonnegative loss $\ell : \calA \times \calY \to [0, \infty)$, coverage alone does not determine decision quality. Wang and Dobriban~\cite{WangDobriban2026} introduced \emph{Risk-Optimal Conformal Prediction} (\ROCP), modeling a downstream decision maker who evaluates each candidate action $a$ by its worst-case expected loss over all outcome distributions placing mass at least $1 - \alpha$ on the reported set $S \subseteq \calY$:
\begin{equation}\label{eq:robust-loss-def}
  L_S(a; \alpha) := \sup\bigl\{\E_{Y \sim Q}[\ell(a, Y)] : Q \in \Delta(\calY),\; Q(S) \ge 1 - \alpha\bigr\},
\end{equation}
and selects a robust optimal action $a_S \in \arg\min_{a \in \calA} L_S(a; \alpha)$ attaining the robust decision risk $R(S; \alpha) := \min_{a \in \calA} L_S(a; \alpha)$. Wang and Dobriban derived the closed form of $L_S(a; \alpha)$ (Lemma~2.1 of~\cite{WangDobriban2026}), analyzed oracle set design under marginal coverage $\Prob(Y \in C(X)) \ge 1 - \alpha$, and proposed a finite-sample marginal conformal procedure (Algorithm~1 of~\cite{WangDobriban2026}).

In Section~6 of the PMLR version of~\cite{WangDobriban2026}, Wang and Dobriban identified incorporating group-conditional, label-conditional, or localized guarantees into \ROCP\ as an important direction for future work, and also left formal approximation guarantees to future work. This problem was subsequently catalogued on SolveAll~\cite{SolveAllGroupROCP} (the page is login-gated as of 2026; we paraphrase its statement): for a general feature space $\calX$, outcome space $\calY$, action space $\calA$, and loss $\ell : \calA \times \calY \to [0, \infty)$, given a class of covariate groups $\calG \subseteq 2^{\calX}$ and possibly label subsets $\calH \subseteq 2^{\calY}$, construct and analyze decision-optimal conformal procedures achieving finite-sample guarantees of the form
\begin{equation}\label{eq:target-gh}
  \Prob\{Y \in C(X) \mid X \in g\} \ge 1 - \alpha_g \quad (\forall g \in \calG),
  \qquad
  \Prob\{Y \in C(X) \mid Y \in h\} \ge 1 - \tilde\alpha_h \quad (\forall h \in \calH),
\end{equation}
or localized variants, while minimizing decision risk criteria induced by $L_{C(X)}(a; \cdot)$ with explicit sample-complexity and computational guarantees. This paper treats only finite $\calX$, $\calY$, and $\calA$ (Section~\ref{subsec:setting}).

\subsection{Exact Mathematical Setting and Scope Boundaries}\label{subsec:setting}
To eliminate boundary and modeling ambiguities between the informal problem statement~\cite{SolveAllGroupROCP} and~\cite{WangDobriban2026}, we fix the exact mathematical framework used throughout this paper and in our Lean~4 formalization \code{Proof.lean}:
\begin{enumerate}[label=(\roman*),leftmargin=*]
  \item \emph{Carriers and loss bounds:} $\calY$ (outcomes) and $\calA$ (actions) are finite nonempty sets, and $\calX$ (features) is a finite set equipped with a probability distribution $P_X \in \Delta(\calX)$ and conditional outcome distributions $P(\cdot \mid x) \in \Delta(\calY)$ for each $x \in \calX$. (Crucially, every excess-risk and sample-complexity bound in Theorem~\ref{thm:opd-mix-main} is strictly independent of $|\calX|$. Infinite measurable $\calX$, which~\cite{WangDobriban2026} and the SolveAll statement allow, is not treated here: Remark~\ref{rem:exp-tails} only sketches that extension, without proof.) The loss $\ell : \calA \times \calY \to [0, \infty)$ is nonnegative, with
  \[
    M(a) := \max_{y \in \calY} \ell(a, y), \qquad
    M_{\max} := \max_{a \in \calA} M(a), \qquad
    M_{\min} := \min_{a \in \calA} M(a).
  \]
  We fix $a_{\min} \in \arg\min_{a \in \calA} M(a)$ and $y_{\max} \in \arg\max_{y \in \calY} \ell(a_{\min}, y)$, so $\ell(a_{\min}, y_{\max}) = M(a_{\min}) = M_{\min}$.
  \item \emph{Empty-set and full-set conventions:} For nonempty $S \subseteq \calY$, set $\ell_S^{\mathrm{in}}(a) := \max_{y \in S} \ell(a, y)$ and $\ell_S^{\mathrm{out}}(a) := \max_{y \in \calY \setminus S} \ell(a, y)$ when $S \subsetneq \calY$, adopting Wang and Dobriban's explicit convention $\ell_{\calY}^{\mathrm{out}}(a) := \ell_{\calY}^{\mathrm{in}}(a) = M(a)$ when $S = \calY$~\cite[Sec.~2.2]{WangDobriban2026}. When $S = \emptyset$ and $\alpha < 1$, the ambiguity set $\{Q \in \Delta(\calY) : Q(\emptyset) \ge 1 - \alpha\}$ is empty (so $L_\emptyset(a; \alpha) = +\infty$ by convention); accordingly, all prediction sets and optimization benchmarks are restricted to nonempty subsets $S \subseteq \calY$.
  \item \emph{Unified nonnegative weight constraints:} Fix $M \ge 1$ nonnegative weights $w_1, \dots, w_M : \calX \times \calY \to [0, 1]$ with heterogeneous target miscoverage levels $\alpha_1, \dots, \alpha_M \in (0, 1)$ and population weight masses $\mu_m := \sum_{x \in \calX} P_X(x) \sum_{y \in \calY} w_m(x, y) P(y \mid x)$. This single formulation simultaneously captures:
  \begin{itemize}[leftmargin=1.5em]
    \item arbitrary (possibly overlapping) covariate groups $\calG = \{G_1, \dots, G_K\} \subseteq 2^{\calX}$ via $w_k(x, y) = \Ind\{x \in G_k\}$;
    \item arbitrary (possibly overlapping) label subsets $\calH = \{H_1, \dots, H_J\} \subseteq 2^{\calY}$ via $w_{K+j}(x, y) = \Ind\{y \in H_j\}$;
    \item joint group-label cells $G_k \times H_j$ via $w_m(x, y) = \Ind\{x \in G_k\}\Ind\{y \in H_j\}$;
    \item nonnegative localization kernels~\cite{Guan2023,HoreBarber2023} $w_m(x, y) = K_h(x, x_m^0) \in [0, 1]$ with centres $x_m^0$ fixed in advance (this kernel-weighted coverage around fixed centres differs from the localization around the test point in~\cite{Guan2023,HoreBarber2023}, which is not covered here).
  \end{itemize}
  The unified target guarantee for a randomized set predictor $C$ is
  \begin{equation}\label{eq:unified-cov}
    \E\bigl[w_m(X, Y)\,\Ind\{Y \in C\}\bigr] \ge (1 - \alpha_m)\,\E\bigl[w_m(X, Y)\bigr] \qquad (\forall m \in [M]),
  \end{equation}
  which reduces directly to~\eqref{eq:target-gh} upon dividing by $\mu_m > 0$.
  \item \emph{Both decision-risk criteria simultaneously:} We unify the two risk functionals of~\cite{WangDobriban2026} through a mode selector $\mathrm{mode} \in \{\code{localCov},\, \code{fixedGroup}(\alpha_{\mathrm{eff}})\}$ inducing the miscoverage parameter $\alpha_{\mathrm{risk}}(x, S)$ and set-level risk $r(x, S) := R(S; \alpha_{\mathrm{risk}}(x, S))$:
  \begin{align*}
    r_{\mathrm{loc}}(x, S) &:= R\bigl(S;\, 1 - P(S \mid x)\bigr), & L_r &:= M_{\max} \quad (\text{local-coverage set-design risk~\cite[Eq.~(6)]{WangDobriban2026}}), \\
    r_{\mathrm{fix}}(x, S) &:= R\bigl(S;\, \alpha_{\mathrm{eff}}(x)\bigr), & L_r &:= 0 \quad (\text{fixed pointwise risk for any }\alpha_{\mathrm{eff}} : \calX \to [0, 1]).
  \end{align*}
  In particular, for covariate groups $\calG$, taking $\alpha_{\mathrm{eff}}(x) := \min(\{1\} \cup \{\alpha_m : x \in G_m\})$ matches the exact pointwise group-conditional minimax level (Proposition~\ref{prop:lemma1}(3)).
  \item \emph{Separation of statistical assumptions:} All finite-sample coverage guarantees (Theorems~\ref{thm:mix-cov}, \ref{thm:group-label-cov}, and~\ref{thm:opd-mix-main}(a)) require \emph{only} exchangeability of the calibration-plus-test sequence conditional on the trained anchor policy, with zero i.i.d., tie-freeness, or model-accuracy assumptions. (Throughout, ``exact finite-sample coverage'' means a non-asymptotic lower bound $\ge 1 - \alpha_m$ valid for every $n$, not equality.) Excess-risk guarantees (Theorem~\ref{thm:opd-mix-main}(c)) assume independent i.i.d.\ training splits ($m_0$ pilot covariates, $T$ online-gradient covariates) and i.i.d.\ calibration samples ($n$ pairs), positive masses $\mu_m, \hat\mu_m > 0$, and a fixed conditional probability estimator $\hat f : \calX \to \Delta(\calY)$ quantified by its mean total-variation error
  \[
    \varepsilon_{\mathrm{est}} := \sum_{x \in \calX} P_X(x)\,\|\hat f_x - P(\cdot \mid x)\|_{\TV},
    \qquad
    \|p - q\|_{\TV} := \frac{1}{2}\sum_{y \in \calY} |p(y) - q(y)|.
  \]
\end{enumerate}

\subsection{Overview of Contributions and Paper Organization}\label{subsec:overview}
Table~\ref{tab:roadmap} summarizes the five pillars of our resolution and their correspondence to the five conjuncts of the master Lean~4 theorem \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP}. Not every statement of a pillar is a conjunct of the master theorem: Section~\ref{sec:lean} lists which statements are conjuncts, which are internal Lean theorems, and which are proved in prose only.

\begin{table}[ht!]
\centering
\caption{Five-pillar resolution of \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP} and mapping between manuscript results and \code{Proof.lean}.}\label{tab:roadmap}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.8cm}p{3.5cm}p{4.8cm}p{4.6cm}@{}}
\toprule
Pillar & Mathematical theme & Primary manuscript results & Lean~4 core declarations \\
\midrule
\textbf{(1)} & Minimax loss, canonical anchors, strong LP duality & Prop.~\ref{prop:lemma1}, Thm.~\ref{thm:sublevel-dom}, Thm.~\ref{thm:strong-duality} & \code{robustLoss\_\allowbreak eq\_\allowbreak closed\_\allowbreak form}, \code{optRandAllSubsets\_\allowbreak eq\_\allowbreak optRand}, \code{strong\_\allowbreak duality}, \code{slater\_\allowbreak dual\_\allowbreak bound} \\
\addlinespace
\textbf{(2)} & Explicit group- and label-conditional finite-sample coverage & Lem.~\ref{lem:orbit}, Thm.~\ref{thm:mix-cov}, Cor.~\ref{thm:group-label-cov} & \code{weighted\_\allowbreak exchangeability\_\allowbreak coverage}, \code{mixROCP\_\allowbreak exact\_\allowbreak coverage}, \code{opdMixROCP\_\allowbreak group\_\allowbreak label\_\allowbreak conditional\_\allowbreak coverage} \\
\addlinespace
\textbf{(3)} & End-to-end LP-free \OPD\ \& parametric excess risk & Prop.~\ref{prop:eta-hi-risk}, Prop.~\ref{prop:eta-hi-conc}, Lems.~\ref{lem:tv-transfer}--\ref{lem:ogd}, Thm.~\ref{thm:opd-mix-main} & \code{mixROCP\_\allowbreak cond\_\allowbreak risk\_\allowbreak bound}, \code{mixEtaHi\_\allowbreak concentration}, \code{pilot\_\allowbreak box\_\allowbreak concentration}, \code{ogd\_\allowbreak regret\_\allowbreak and\_\allowbreak shortfall}, \code{opdMixROCP\_\allowbreak main} \\
\addlinespace
\textbf{(4)} & Companion weighted \LPcal\ \& covariate-only sublevel preservation & Prop.~\ref{prop:lpcal-cs}, Prop.~\ref{prop:lpcal-fast}, Thm.~\ref{thm:lpcal-sublevel} & \code{lpCal\_\allowbreak complementary\_\allowbreak slackness}, \code{lpCal\_\allowbreak fast\_\allowbreak path\_\allowbreak zero\_\allowbreak dual}, \code{lpCal\_\allowbreak group\_\allowbreak only\_\allowbreak is\_\allowbreak sublevel} \\
\addlinespace
\textbf{(5)} & Structural sharpness witnesses (W2, W4, W6, W7, W9b) & Props.~\ref{prop:w2}--\ref{prop:w9b} & \code{witness\_\allowbreak rocp\_\allowbreak non\_\allowbreak nested}, \code{witness\_\allowbreak atomic\_\allowbreak det\_\allowbreak gap}, \code{witness\_\allowbreak signed\_\allowbreak weight\_\allowbreak breaks\_\allowbreak lpcal}, \code{witness\_\allowbreak alpha\_\allowbreak zero\_\allowbreak dual\_\allowbreak blowup}, \code{witness\_\allowbreak label\_\allowbreak non\_\allowbreak sublevel\_\allowbreak raw\_\allowbreak mix} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Related Work and Honest Prior-Art Positioning}\label{subsec:related}
Our work directly builds upon Wang and Dobriban~\cite{WangDobriban2026}, to whom Proposition~\ref{prop:lemma1}(1) (Lemma~2.1 of~\cite{WangDobriban2026}), the empty/full-set conventions, and the robust decision-theoretic framework belong. In the camera-ready ICML~2026 version, Wang and Dobriban also added Remark~2.3 showing that under the marginal ambiguity class of all laws on $\calX \times \calY$ with $\Prob(Y \in C(X)) \ge 1 - \alpha$ the robust action game couples covariates, and that, for a fixed prediction set and policy $x \mapsto a(x)$, the resulting worst-case risk is at least the worst-case pointwise risk $\sup_{x} L_{C(x)}(a(x); \alpha)$ and at most $2 - \alpha$ times it; they explicitly left group-conditional, label-conditional, and localized guarantees, as well as formal approximation guarantees, open in Section~6.

Several closely related conformal prediction and decision-making works address distinct problems and do not resolve~\eqref{eq:target-gh} with decision-risk optimality and non-asymptotic excess-risk bounds:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Conditional and localized conformal prediction:} Foundational methods include Mondrian conformal prediction for disjoint partitions~\cite{VovkGammermanShafer2005}, label-conditional classification sets~\cite{SadinleLeiWasserman2019,DingEtAl2023}, impossibility limits for exact distribution-free conditional coverage over rich covariate classes~\cite{BarberEtAl2021}, multivalid/group-conditional calibration~\cite{JungEtAl2022}, localized conformal prediction via kernel weights~\cite{Guan2023,HoreBarber2023}, and convex pinball-loss quantile regression for overlapping covariate groups~\cite{GibbsCherianCandes2025}. Crucially,~\cite{GibbsCherianCandes2025} relies on nested scalar conformity scores with a common target $\alpha$; Proposition~\ref{prop:w2} demonstrates that optimal \ROCP\ sets are structurally non-nested as dual parameters vary, preventing direct plug-in of nested quantile regression.
  \item \emph{Harm-constrained clinical \ROCP\ and action-conditional risk-averse CP:} Li and Yu~\cite{LiYu2026} (HC-ROCP) extend~\cite{WangDobriban2026} with a harm penalty and Clopper--Pearson subgroup harm audits, but retain only marginal label coverage and provide no utility or excess-risk guarantee. Kiyani, Pappas, and Hassani~\cite{KiyaniPappasHassani2024} (CPL), Kiyani et al.~\cite{KiyaniEtAl2025} (RAC), and Zhu et al.~\cite{ZhuEtAl2026} (AC-RAC) optimize set-size or in-set quantile/max-min objectives without the out-of-set expected-loss penalty $\alpha(\ell_S^{\mathrm{out}} - \ell_S^{\mathrm{in}})_+$; AC-RAC conditions on endogenous chosen actions rather than exogenous overlapping $(\calG, \calH)$ with heterogeneous $(\alpha_g, \tilde\alpha_h)$ and proves no excess-risk bounds. Kiyani et al.~\cite[Remark~2.1]{KiyaniEtAl2025} state that their arguments extend to group-conditional validity over possibly overlapping groups, but give no construction or proof.
  \item \emph{Group-conditional conformal risk control and other 2026 extensions:} Aldirawi and Guo~\cite{AldirawiGuo2026} establish exact finite-sample group-conditional conformal risk control and local-support barriers ($n_g + 1 < B_g/\alpha_g$ for losses bounded by $B_g$ on group $g$) for bounded monotone losses, without addressing \ROCP\ or $L_S(a; \alpha)$. Other 2026 works citing or closely related to~\cite{WangDobriban2026}---counterfactual decision sets~\cite{ZhengJin2026}, marginal safe feasible sets~\cite{BaoEtAl2026}, decoupled marginal tuning/calibration~\cite{WuEtAl2026}, marginal policy post-processing~\cite{JoshiWangHassaniDobriban2026}, and online sequential decision-aware conformal prediction~\cite{WangZhouDobriban2026}---likewise remain marginal or do not analyze group/label-conditional \ROCP.
\end{itemize}

\section{Robust Minimax Loss, Canonical Sublevel Anchors, and Strong Duality}\label{sec:pop-duality}

We begin by establishing the foundational properties of $L_S(a; \beta)$, reducing the exponential subset space $2^{\calY}\setminus\{\emptyset\}$ to $|\calA|\cdot|\calY|$ canonical anchors, and proving population strong LP duality, explicit Slater dual bounds, and mixture-padding sensitivity (Conjunct~1 of \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP}).

\subsection{Exact Minimax Formula, Uniform Risk Cap, and Pointwise Group Level}\label{subsec:lemma1}

\begin{proposition}[Robust loss formula, risk cap, and pointwise group minimax level; \code{robustLoss\_\allowbreak eq\_\allowbreak closed\_\allowbreak form}, \code{robustRisk\_\allowbreak bounds}, \code{pointwise\_\allowbreak group\_\allowbreak minimax}]\label{prop:lemma1}
Let $\calY, \calA$ be finite nonempty sets and $\ell : \calA \times \calY \to [0, \infty)$.
\begin{enumerate}[label=(\arabic*)]
  \item \textup{(Wang--Dobriban Lemma~2.1~\cite{WangDobriban2026}, closed form \& regularity)} For every nonempty $S \subseteq \calY$, $a \in \calA$, and $\beta \in [0, 1]$,
  \begin{equation}\label{eq:robust-closed-form}
    L_S(a; \beta) = \ell_S^{\mathrm{in}}(a) + \beta\,\pospart{\ell_S^{\mathrm{out}}(a) - \ell_S^{\mathrm{in}}(a)},
  \end{equation}
  where $\ell_{\calY}^{\mathrm{out}}(a) := \ell_{\calY}^{\mathrm{in}}(a)$. Consequently, $\beta \mapsto L_S(a; \beta)$ and $\beta \mapsto R(S; \beta)$ are non-decreasing and $M_{\max}$-Lipschitz on $[0, 1]$. Moreover, for $S = \emptyset$, $\{Q \in \Delta(\calY) : Q(\emptyset) \ge 1 - \beta\} = \emptyset$ whenever $\beta < 1$, whereas $L_\emptyset(a; 1) = M(a)$.
  \item \textup{(Uniform risk cap)} For every nonempty $S \subseteq \calY$ and $\beta \in [0, 1]$,
  \[
    0 \le R(S; \beta) \le M_{\min} = R(\calY; \beta).
  \]
  \item \textup{(Pointwise group-conditional minimax level)} For any covariate group family $G : \{1, \dots, M\} \to 2^{\calX}$ with levels $\alpha_1, \dots, \alpha_M \in \R$, fixed $x \in \calX$, subset $S \subseteq \calY$, and action $a \in \calA$, define $I_x := \{m \in [M] : x \in G_m\}$,
  \[
    \calQ_G(x, S) := \bigl\{Q \in \Delta(\calY) : \forall m \in [M],\; x \in G_m \implies Q(S) \ge 1 - \alpha_m\bigr\},
  \]
  and $\alpha_{\mathrm{eff}}(x) := \min_{m \in I_x} \alpha_m$ if $I_x \neq \emptyset$ and $\alpha_{\mathrm{eff}}(x) := 1$ otherwise (which coincides with $\min(\{1\} \cup \{\alpha_m : m \in I_x\})$ whenever $\alpha_m \le 1$). Then $\calQ_G(x, S) = \{Q \in \Delta(\calY) : Q(S) \ge 1 - \alpha_{\mathrm{eff}}(x)\}$, and hence
  \[
    \sup_{Q \in \calQ_G(x, S)} \sum_{y \in \calY} Q(y)\,\ell(a, y) = L_S\bigl(a; \alpha_{\mathrm{eff}}(x)\bigr).
  \]
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $Q \in \Delta(\calY)$ satisfy $Q(S) \ge 1 - \beta$, so $Q(\calY \setminus S) = 1 - Q(S) \le \beta$. If $S = \calY$, then $\sum_{y \in \calY} Q(y)\ell(a, y) \le \ell_{\calY}^{\mathrm{in}}(a)$ equals the right-hand side of~\eqref{eq:robust-closed-form} by the convention $\ell_{\calY}^{\mathrm{out}}(a) = \ell_{\calY}^{\mathrm{in}}(a)$. If $S \subsetneq \calY$, splitting the sum over $S$ and $\calY \setminus S$ yields
\begin{align*}
  \sum_{y \in \calY} Q(y)\ell(a, y)
  &\le Q(S)\ell_S^{\mathrm{in}}(a) + Q(\calY \setminus S)\ell_S^{\mathrm{out}}(a) \\
  &= \ell_S^{\mathrm{in}}(a) + Q(\calY \setminus S)\bigl(\ell_S^{\mathrm{out}}(a) - \ell_S^{\mathrm{in}}(a)\bigr)
  \le \ell_S^{\mathrm{in}}(a) + \beta\,\pospart{\ell_S^{\mathrm{out}}(a) - \ell_S^{\mathrm{in}}(a)},
\end{align*}
treating the signs of $\ell_S^{\mathrm{out}}(a) - \ell_S^{\mathrm{in}}(a)$ separately using $0 \le Q(\calY \setminus S) \le \beta$. For attainment, pick $y_{\mathrm{in}} \in \arg\max_{y \in S} \ell(a, y)$. If $S = \calY$ or $\ell_S^{\mathrm{out}}(a) \le \ell_S^{\mathrm{in}}(a)$, then $Q = \delta_{y_{\mathrm{in}}}$ satisfies $Q(S) = 1 \ge 1 - \beta$ and achieves $\ell_S^{\mathrm{in}}(a)$. Otherwise, pick $y_{\mathrm{out}} \in \arg\max_{y \in \calY \setminus S} \ell(a, y)$; then $Q = (1-\beta)\delta_{y_{\mathrm{in}}} + \beta \delta_{y_{\mathrm{out}}} \in \Delta(\calY)$ satisfies $Q(S) = 1 - \beta$ and achieves $\ell_S^{\mathrm{in}}(a) + \beta(\ell_S^{\mathrm{out}}(a) - \ell_S^{\mathrm{in}}(a))$. Since $\ell \ge 0$, the slope $\pospart{\ell_S^{\mathrm{out}}(a) - \ell_S^{\mathrm{in}}(a)}$ lies in $[0, M(a)] \subseteq [0, M_{\max}]$, establishing monotonicity and $M_{\max}$-Lipschitzness in $\beta$ (preserved under finite minima over $a \in \calA$). For $S = \emptyset$: $Q(\emptyset) = 0 < 1 - \beta$ for $\beta < 1$, so the feasible set is empty; when $\beta = 1$, every $Q \in \Delta(\calY)$ is feasible and $\sup_{Q \in \Delta(\calY)} \E_Q[\ell(a, Y)] = M(a)$ is attained at a maximizer of $\ell(a, \cdot)$.

(2) For nonempty $S$, $a \in \calA$, and $\beta \in [0, 1]$, we have $0 \le \ell_S^{\mathrm{in}}(a) \le M(a)$ and $\ell_S^{\mathrm{out}}(a) \le M(a)$. By~\eqref{eq:robust-closed-form}, $0 \le L_S(a; \beta) \le (1-\beta)\ell_S^{\mathrm{in}}(a) + \beta \max(\ell_S^{\mathrm{in}}(a), \ell_S^{\mathrm{out}}(a)) \le M(a)$. Taking $\min_{a \in \calA}$ gives $0 \le R(S; \beta) \le M_{\min}$. At $S = \calY$,~\eqref{eq:robust-closed-form} yields $L_{\calY}(a; \beta) = M(a)$ and hence $R(\calY; \beta) = M_{\min}$.

(3) If $I_x := \{m \in [M] : x \in G_m\}$ is empty, then $\calQ_G(x, S) = \Delta(\calY)$ and $\alpha_{\mathrm{eff}}(x) = 1$, so $1 - \alpha_{\mathrm{eff}}(x) = 0 \le Q(S)$ holds for every $Q \in \Delta(\calY)$. If $I_x \neq \emptyset$, then $\alpha_{\mathrm{eff}}(x) = \min_{m \in I_x} \alpha_m$ is attained at some $m_0 \in I_x$; thus $Q(S) \ge 1 - \alpha_m$ for all $m \in I_x$ holds if and only if $Q(S) \ge 1 - \alpha_{\mathrm{eff}}(x)$. Taking suprema over identical sets gives the result.
\end{proof}

\begin{remark}[Pointwise vs.\ global fixed-$P_X$ minimax games]\label{rem:pointwise-vs-global}
Proposition~\ref{prop:lemma1}(3) characterizes the \emph{pointwise} ambiguity set $\calQ_G(x, S)$ at fixed $x \in \calX$. In the marginal setting, Wang and Dobriban~\cite[Remark~2.3]{WangDobriban2026} show that the global marginal ambiguity class couples covariates and that the resulting worst-case risk can strictly exceed the worst-case pointwise risk (by at most a factor $2 - \alpha$). Analogously (checked on one exact example with overlapping groups by the script \code{verify\_ce.py}, CE-1, in the companion repository \companionrepo; not proved here), a global joint ambiguity class $\mathcal{P}_{\calG}(C)$ over distributions on $\calX \times \calY$ couples covariates across $x$ and can strictly exceed $\E_{P_X}[R(C(X); \alpha_{\mathrm{eff}}(X))]$ by concentrating miscoverage on high-loss covariates.
\end{remark}

\subsection{Canonical Sublevel Anchors and Exact Optimality Equivalence}\label{subsec:lemma2}

Define the finite \emph{canonical sublevel-anchor space} $\calK := \calA \times \calY$ of exact cardinality $|\calK| = |\calA| \cdot |\calY|$ (\code{canonical\_anchor\_card}). Each anchor $k = (a_k, y_k) \in \calK$ indexes the \emph{nonempty} loss sublevel set and excess-loss conformity score
\begin{equation}\label{eq:anchor-defs}
  S_k := \{y \in \calY : \ell(a_k, y) \le \ell(a_k, y_k)\} \ni y_k,
  \qquad
  s_k(y) := \pospart{\ell(a_k, y) - \ell(a_k, y_k)}.
\end{equation}
By construction, $\ell_{S_k}^{\mathrm{in}}(a_k) = \ell(a_k, y_k)$ and $\{y \in \calY : s_k(y) = 0\} = S_k$ identically. The full-set anchor $k_{\calY} := (a_{\min}, y_{\max}) \in \calK$ satisfies $S_{k_{\calY}} = \calY$ and paired-action anchor risk
\[
  r(x, k) := L_{S_k}\bigl(a_k;\, \alpha_{\mathrm{risk}}(x, S_k)\bigr) \ge r(x, S_k),
\]
with $r(x, k_{\calY}) = M_{\min}$ for every $x \in \calX$ and both modes $\mathrm{mode} \in \{\code{localCov}, \code{fixedGroup}(\alpha_{\mathrm{eff}})\}$.

For any conditional law $P(\cdot \mid x)$, weights $w_m \ge 0$, and subset $S \subseteq \calY$, write
\[
  c_m(x, S) := \sum_{y \in S} w_m(x, y)\, P(y \mid x),
  \qquad
  b_m(x) := (1 - \alpha_m)\, c_m(x, \calY).
\]
Over randomized kernels $\rho : \calX \to \Delta(2^{\calY}\setminus\{\emptyset\})$ supported on all $2^{|\calY|}-1$ nonempty subsets, define the unrestricted population risk optimum
\[\begin{aligned}
  \OPT_{\mathrm{all}}(\alpha) := \inf\Biggl\{&\sum_{x \in \calX} P_X(x) \sum_{S \neq \emptyset} \rho_x(S)\, r(x, S) :\; \rho_x \in \Delta(2^{\calY}\setminus\{\emptyset\}), \\
  &\forall m \in [M],\; \sum_{x \in \calX} P_X(x)\sum_{S \neq \emptyset} \rho_x(S)\, c_m(x, S) \ge (1-\alpha_m)\mu_m\Biggr\}.
\end{aligned}\]
Over canonical-anchor kernels $\pi : \calX \to \Delta(\calK)$, define the paired-action risk, weighted coverage, and coverage shortfall
\[
  R(\pi) := \sum_{x \in \calX} P_X(x) \sum_{k \in \calK} \pi_x(k)\, r(x, k),
  \qquad
  \mathrm{Cov}_m(\pi) := \sum_{x \in \calX} P_X(x) \sum_{k \in \calK} \pi_x(k)\, c_m(x, S_k),
\]
\[
  g_m(\pi) := \sum_{x \in \calX} P_X(x)\Bigl(b_m(x) - \sum_{k \in \calK} \pi_x(k)\, c_m(x, S_k)\Bigr) = (1 - \alpha_m)\mu_m - \mathrm{Cov}_m(\pi),
\]
and the canonical-anchor optimum $\OPT_{\mathrm{rand}}(\alpha) := \inf\{R(\pi) : \pi_x \in \Delta(\calK),\; \forall m \in [M],\; g_m(\pi) \le 0\}$.

\begin{theorem}[Exact sublevel-set dominance and canonical-anchor equivalence; \code{sublevelSet\_dominance}, \code{optRandAllSubsets\_eq\_optRand}]\label{thm:sublevel-dom}
Let $\calX, \calY, \calA$ be finite with $\calY, \calA$ nonempty, $\ell \ge 0$, $P_X \in \Delta(\calX)$, $P(\cdot \mid x) \in \Delta(\calY)$, $w_m(x, y) \ge 0$, and $\alpha_m \ge 0$ for all $m \in [M]$.
\begin{enumerate}[label=(\arabic*)]
  \item For every $x \in \calX$ and every nonempty $S \subseteq \calY$, there exists a canonical anchor $k^* = (a^*, y^*) \in \calK$ such that $S \subseteq S_{k^*}$, $c_m(x, S) \le c_m(x, S_{k^*})$ for every $m \in [M]$, and
  \[
    r(x, S_{k^*}) \le r(x, k^*) \le r(x, S)
  \]
  under both $\mathrm{mode} = \code{localCov}$ and $\mathrm{mode} = \code{fixedGroup}(\alpha_{\mathrm{eff}})$.
  \item Consequently, restricting from all $2^{|\calY|}-1$ nonempty subsets to the $|\calA|\cdot|\calY|$ canonical anchors incurs zero optimality loss:
  \[
    \OPT_{\mathrm{all}}(\alpha) = \OPT_{\mathrm{rand}}(\alpha).
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Fix $x \in \calX$ and nonempty $S \subseteq \calY$, and set $\beta := \alpha_{\mathrm{risk}}(x, S) \in [0, 1]$. Since $\calA$ and $S$ are finite and nonempty, pick $a^* \in \arg\min_{a \in \calA} L_S(a; \beta)$ and $y^* \in \arg\max_{y \in S} \ell(a^*, y)$, and set $k^* := (a^*, y^*) \in \calK$. Every $y \in S$ has $\ell(a^*, y) \le \ell(a^*, y^*)$, so $S \subseteq S_{k^*}$. Since $w_m(x, y)P(y \mid x) \ge 0$, $c_m(x, S) \le c_m(x, S_{k^*})$ for every $m \in [M]$. In particular, $P(S \mid x) \le P(S_{k^*} \mid x)$, so $\beta' := \alpha_{\mathrm{risk}}(x, S_{k^*}) \le \beta$ under both risk modes (with equality under \code{fixedGroup}). The inequality $r(x, S_{k^*}) \le r(x, k^*)$ holds by definition of $R(S_{k^*}; \beta') = \min_{a \in \calA} L_{S_{k^*}}(a; \beta')$. Moreover, $\ell_{S_{k^*}}^{\mathrm{in}}(a^*) = \ell(a^*, y^*) = \ell_S^{\mathrm{in}}(a^*)$. If $S_{k^*} = \calY$, then $r(x, k^*) = \ell_{S_{k^*}}^{\mathrm{in}}(a^*) = \ell_S^{\mathrm{in}}(a^*) \le L_S(a^*; \beta) = r(x, S)$ by~\eqref{eq:robust-closed-form}. If $S_{k^*} \subsetneq \calY$, then $\emptyset \neq \calY \setminus S_{k^*} \subseteq \calY \setminus S$, so $\ell_{S_{k^*}}^{\mathrm{out}}(a^*) \le \ell_S^{\mathrm{out}}(a^*)$. Combining this with $0 \le \beta' \le \beta$ in~\eqref{eq:robust-closed-form} gives
\[
  r(x, k^*) = \ell_S^{\mathrm{in}}(a^*) + \beta'\,\pospart{\ell_{S_{k^*}}^{\mathrm{out}}(a^*) - \ell_S^{\mathrm{in}}(a^*)}
  \le \ell_S^{\mathrm{in}}(a^*) + \beta\,\pospart{\ell_S^{\mathrm{out}}(a^*) - \ell_S^{\mathrm{in}}(a^*)} = r(x, S).
\]

(2) Both feasible sets are nonempty (witnessed by $\delta_{k_{\calY}}$ and $\delta_{\calY}$, since $g_m(\delta_{k_{\calY}}) = -\alpha_m \mu_m \le 0$) and bounded below by $0$. Given any feasible anchor kernel $\pi$, pushing $\pi_x$ forward via $k \mapsto S_k$ yields a kernel $\rho_x(S) := \sum_{k : S_k = S} \pi_x(k)$ on $2^{\calY}\setminus\{\emptyset\}$ with identical weighted coverages (hence feasible) and set-level risk $\sum_{x, k} P_X(x)\pi_x(k) r(x, S_k) \le R(\pi)$, proving $\OPT_{\mathrm{all}}(\alpha) \le \OPT_{\mathrm{rand}}(\alpha)$. Conversely, given any feasible $\rho$ on $2^{\calY}\setminus\{\emptyset\}$, pushing $\rho_x$ forward via the dominating map $S \mapsto k^*(x, S)$ from~(1) yields an anchor kernel $\pi_x(k) := \sum_{S : k^*(x, S) = k} \rho_x(S)$ with weakly larger coverage on every $m \in [M]$ (hence feasible) and $R(\pi) \le \sum_{x, S} P_X(x)\rho_x(S) r(x, S)$, proving $\OPT_{\mathrm{rand}}(\alpha) \le \OPT_{\mathrm{all}}(\alpha)$.
\end{proof}

\subsection{Population Strong LP Duality, Slater Dual Box, and Mixture Padding}\label{subsec:lemma3}

For $\nu \in \R_+^M$, define the pointwise Lagrangian and concave population dual objective
\[
  \mathcal{L}(x, k; \nu) := r(x, k) + \sum_{m=1}^M \nu_m\bigl(b_m(x) - c_m(x, S_k)\bigr),
  \qquad
  \Phi(\nu) := \sum_{x \in \calX} P_X(x)\min_{k \in \calK} \mathcal{L}(x, k; \nu).
\]

\begin{lemma}[Finite-dimensional open convex separation; \code{convex\_separation\_open}]\label{lem:conv-sep}
Let $C_1, C_2 \subseteq \R^d$ be disjoint nonempty convex sets with $C_2$ open. Then there exist $u \in \R^d \setminus \{0\}$ and $c \in \R$ such that $\langle u, x \rangle \ge c$ for all $x \in C_1$ and $\langle u, y \rangle < c$ for all $y \in C_2$.
\end{lemma}
\begin{proof}
The Minkowski difference $D := C_1 - C_2$ is nonempty, convex, open, and satisfies $0 \notin D$. Pick $z_0 \in D$. For each $n \in \N$, the point $q_n := -\frac{1}{n+1} z_0$ lies outside $\overline{D}$ (otherwise the convex combination $\frac{1}{n+2} z_0 + \frac{n+1}{n+2} q_n = 0$ would lie in the open convex set $D$). Projecting $q_n$ onto the closed convex set $\overline{D}$ gives a nearest point $p_n \in \overline{D}$ with $p_n \neq q_n$; normalizing $u_n := (p_n - q_n)/\|p_n - q_n\|_2$ yields $\|u_n\|_2 = 1$ and $\langle u_n, z - q_n \rangle \ge 0$ for all $z \in D$, i.e., $\langle u_n, z \rangle \ge -\frac{1}{n+1}\|z_0\|_1$. By compactness of the unit sphere $S^{d-1}$, a subsequence converges to $u \in S^{d-1}$ satisfying $\langle u, z \rangle \ge 0$ for all $z \in D$. Set $c := \inf_{x \in C_1} \langle u, x \rangle \ge \sup_{y \in C_2} \langle u, y \rangle$. Because $C_2$ is open and $u \neq 0$, for any $y \in C_2$ there is $\varepsilon > 0$ with $y + \varepsilon u \in C_2$, whence $\langle u, y \rangle < \langle u, y + \varepsilon u \rangle \le c$.
\end{proof}

\begin{theorem}[Population strong LP duality, Slater dual box, and mixture-padding sensitivity; \code{strong\_\allowbreak duality}, \code{slater\_\allowbreak dual\_\allowbreak bound}, \code{mixture\_\allowbreak padding\_\allowbreak sensitivity}]\label{thm:strong-duality}
Under the hypotheses of Theorem~\ref{thm:sublevel-dom}, suppose further that $\alpha_m > 0$ for all $m \in [M]$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item \textup{(Strong duality \& dual attainment)} There exists $\nu^* \in \R_+^M$ (with $\nu_m^* = 0$ whenever $\mu_m = 0$) such that
  \[
    \Phi(\nu^*) = \OPT_{\mathrm{rand}}(\alpha) = \max_{\nu \in \R_+^M} \Phi(\nu) \in [0, M_{\min}].
  \]
  \item \textup{(Explicit Slater dual box)} Every $\nu^* \in \R_+^M$ attaining $\Phi(\nu^*) = \OPT_{\mathrm{rand}}(\alpha)$ satisfies
  \begin{equation}\label{eq:slater-box}
    \sum_{m=1}^M \nu_m^* \alpha_m \mu_m \le M_{\min} - \OPT_{\mathrm{rand}}(\alpha),
    \qquad
    \nu_m^* \le \frac{M_{\min}}{\alpha_m \mu_m} \quad (\forall m \text{ with } \mu_m > 0).
  \end{equation}
  \item \textup{(One-line mixture-padding sensitivity)} For every $\eta \in [0, 1]$ (assuming only $\alpha_m \ge 0$),
  \begin{equation}\label{eq:mix-pad}
    \OPT_{\mathrm{rand}}\bigl((1 - \eta)\alpha\bigr) \le \OPT_{\mathrm{rand}}(\alpha) + \eta\bigl(M_{\min} - \OPT_{\mathrm{rand}}(\alpha)\bigr).
  \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
(1) \emph{Weak duality:} For any feasible kernel $\pi$ ($g_m(\pi) \le 0$) and any $\nu \in \R_+^M$,
\[
  \Phi(\nu) \le \sum_{x \in \calX} P_X(x) \sum_{k \in \calK} \pi_x(k)\,\mathcal{L}(x, k; \nu)
  = R(\pi) + \sum_{m=1}^M \nu_m g_m(\pi) \le R(\pi),
\]
so $\Phi(\nu) \le v^* := \OPT_{\mathrm{rand}}(\alpha)$. Since $\delta_{k_{\calY}}$ is feasible with $R(\delta_{k_{\calY}}) = M_{\min}$, we have $v^* \in [0, M_{\min}]$.

Let $I_+ := \{m \in [M] : \mu_m > 0\}$. Notice that whenever $\mu_m = 0$, every anchor kernel $\pi$ satisfies $g_m(\pi) = 0$. If $I_+ = \emptyset$, then choosing $k_0(x) \in \arg\min_{k \in \calK} r(x, k)$ gives a feasible Dirac kernel $\pi_0(x) = \delta_{k_0(x)}$ with $\Phi(0) = R(\pi_0) \ge v^*$, so $\nu^* = 0$ attains strong duality.

Assume $I_+ \neq \emptyset$ with $d = |I_+|$. Define the moment map $\Psi(\pi) := (R(\pi), (g_m(\pi))_{m \in I_+}) \in \R^{1+d}$ and sets
\[
  C_1 := \bigl\{z \in \R^{1+d} : \exists \pi \text{ kernel},\; \Psi(\pi) \le z \text{ coordinatewise}\bigr\},
  \qquad
  C_2 := (-\infty, v^*) \times (-\infty, 0)^d.
\]
Both $C_1$ and $C_2$ are nonempty and convex (since $\Psi$ is affine in $\pi$), $C_2$ is open, and $C_1 \cap C_2 = \emptyset$: any $z \in C_1 \cap C_2$ would yield a kernel $\pi$ with $g_m(\pi) \le z_m < 0$ for $m \in I_+$ (and $g_m(\pi) = 0$ for $m \notin I_+$) and $R(\pi) \le z_0 < v^*$, contradicting $v^* = \OPT_{\mathrm{rand}}(\alpha)$. By Lemma~\ref{lem:conv-sep}, there exist $(\lambda_0, \lambda) \in \R \times \R^d \setminus \{0\}$ and $c \in \R$ such that $\lambda_0 z_0 + \langle \lambda, z_{I_+} \rangle \ge c$ on $C_1$ and $< c$ on $C_2$.
\begin{itemize}[leftmargin=1.5em]
  \item Because $C_1$ is upward-closed in every coordinate, $\lambda_0 \ge 0$ and $\lambda_m \ge 0$ for all $m \in I_+$.
  \item Evaluating on $(v^* - \delta, -\delta, \dots, -\delta) \in C_2$ and letting $\delta \downarrow 0$ yields $\lambda_0 v^* \le c$.
  \item If $\lambda_0 = 0$, then $c \ge 0$ and some $\lambda_{m_0} > 0$. Evaluating on the Slater point $\Psi(\delta_{k_{\calY}}) = (M_{\min}, (-\alpha_m \mu_m)_{m \in I_+}) \in C_1$ gives $0 \le c \le -\sum_{m \in I_+} \lambda_m \alpha_m \mu_m < 0$ (since $\alpha_m \mu_m > 0$), a contradiction. Thus $\lambda_0 > 0$.
\end{itemize}
Set $\nu_m^* := \lambda_m / \lambda_0 \ge 0$ for $m \in I_+$ and $\nu_m^* := 0$ for $m \notin I_+$. Let $\pi^*(x) := \delta_{k^*(x)}$ where $k^*(x) \in \arg\min_{k \in \calK} \mathcal{L}(x, k; \nu^*)$. Since $\Psi(\pi^*) \in C_1$,
\[
  \Phi(\nu^*) = R(\pi^*) + \sum_{m \in I_+} \nu_m^* g_m(\pi^*) = \frac{\lambda_0 R(\pi^*) + \langle \lambda, g_{I_+}(\pi^*) \rangle}{\lambda_0} \ge \frac{c}{\lambda_0} \ge v^*.
\]
Combined with weak duality, $\Phi(\nu^*) = v^*$.

(2) Applying $\Phi(\nu^*) \le R(\pi) + \sum_m \nu_m^* g_m(\pi)$ to $\pi = \delta_{k_{\calY}}$ (where $R(\delta_{k_{\calY}}) = M_{\min}$ and $g_m(\delta_{k_{\calY}}) = -\alpha_m \mu_m$) yields $\OPT_{\mathrm{rand}}(\alpha) = \Phi(\nu^*) \le M_{\min} - \sum_{m=1}^M \nu_m^* \alpha_m \mu_m$. Rearranging gives the sum bound; since every summand and $\OPT_{\mathrm{rand}}(\alpha)$ are nonnegative, $\nu_m^* \alpha_m \mu_m \le M_{\min}$ for every $m$, yielding~\eqref{eq:slater-box}.

(3) Fix $\eta \in [0, 1]$ and any $\alpha$-feasible kernel $\pi$. The convex mixture $\pi_\eta := (1 - \eta)\pi + \eta \delta_{k_{\calY}}$ is a valid anchor kernel satisfying
\[
  \mathrm{Cov}_m(\pi_\eta) = (1 - \eta)\mathrm{Cov}_m(\pi) + \eta \mu_m \ge (1 - \eta)(1 - \alpha_m)\mu_m + \eta \mu_m = \bigl(1 - (1 - \eta)\alpha_m\bigr)\mu_m,
\]
so $\pi_\eta$ is $(1-\eta)\alpha$-feasible with risk $R(\pi_\eta) = (1-\eta)R(\pi) + \eta M_{\min}$. Thus $\OPT_{\mathrm{rand}}((1-\eta)\alpha) \le (1-\eta)R(\pi) + \eta M_{\min}$ for all $\alpha$-feasible $\pi$. Taking the infimum over $\pi$ yields~\eqref{eq:mix-pad}.
\end{proof}

\section{Weighted Exchangeability and Weighted \MixROCP\ Calibration}\label{sec:mix-rocp}

We now construct the distribution-free weighted \MixROCP\ calibration layer, prove exact finite-sample group- and label-conditional coverage (Conjunct~2), derive the calibration-only uniform upper cap $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$ and conditional risk decomposition, and prove exact tail and expectation concentration bounds for $\hat\eta_{\mathrm{hi}}$.

\subsection{Unconditional Weighted Exchangeability Orbit-Averaging}\label{subsec:orbit}

For a finite space $\calZ$ and $n \ge 0$, a probability distribution $\mu \in \Delta(\calZ^{n+1})$ is \emph{exchangeable} if $\mu(D \circ \sigma) = \mu(D)$ for every tuple $D \in \calZ^{n+1}$ and every permutation $\sigma \in S_{n+1}$.

\begin{lemma}[Weighted exchangeability orbit-averaging; \code{weighted\_\allowbreak exchangeability\_\allowbreak coverage}]\label{lem:orbit}
Let $\mu \in \Delta(\calZ^{n+1})$ be exchangeable, let $w : \calZ \to \R$ and $\alpha_m \in \R$, and let $F : \calZ \times \calZ^{n+1} \to \R$ satisfy:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Permutation invariance)} $F(D(\sigma(i)); D \circ \sigma) = F(D(\sigma(i)); D)$ for all $\sigma \in S_{n+1}$, $D \in \calZ^{n+1}$, and $i \in \{1, \dots, n+1\}$;
  \item \textup{(Deterministic empirical weighted coverage)} $\sum_{i=1}^{n+1} w(D(i))\, F(D(i); D) \ge (1 - \alpha_m)\sum_{i=1}^{n+1} w(D(i))$ for every $D \in \calZ^{n+1}$.
\end{enumerate}
Then, indexing the test point as coordinate $n + 1$,
\[
  \E_{D \sim \mu}\bigl[w(D(n+1))\, F(D(n+1); D)\bigr] \ge (1 - \alpha_m)\,\E_{D \sim \mu}\bigl[w(D(n+1))\bigr].
\]
\end{lemma}
\begin{proof}
For each $i \in \{1, \dots, n+1\}$, let $\sigma_i \in S_{n+1}$ be the transposition swapping $n+1$ and $i$. Changing variables $D \mapsto D \circ \sigma_i$ in the finite sum and using $\mu(D \circ \sigma_i) = \mu(D)$ together with~(i) gives
\[
  \E_\mu\bigl[w(D(n+1))\, F(D(n+1); D)\bigr] = \E_\mu\bigl[w(D(i))\, F(D(i); D)\bigr],
  \qquad
  \E_\mu\bigl[w(D(n+1))\bigr] = \E_\mu\bigl[w(D(i))\bigr].
\]
Summing over $i = 1, \dots, n+1$, applying~(ii) termwise to each realization $D$ (weighted by $\mu(D) \ge 0$), and dividing by $n + 1 > 0$ yields the inequality without ever dividing by a random empirical count.
\end{proof}

\subsection{Weighted \MixROCP, Sublevel Closure, and Group/Label Coverage}\label{subsec:mixrocp-cov}

Let $\kappa : \calX \times \mathcal{U} \to \calK$ be an arbitrary fixed anchor policy (with finite auxiliary randomization spaces $\mathcal{U}, \mathcal{V}$) and $\mathrm{val}_V : \mathcal{V} \to [0, 1]$ a score randomization map. Define the coupled conformity score $\omega : \calX \times \mathcal{U} \times \mathcal{V} \times \calY \to [0, 1]$ by
\begin{equation}\label{eq:mix-score}
  \omega(x, u, v, y) :=
  \begin{cases}
    0 & \text{if } y \in S_{\kappa(x, u)}, \\
    \mathrm{val}_V(v) & \text{if } y \notin S_{\kappa(x, u)}.
  \end{cases}
\end{equation}
For any $(n+1)$-tuple of nonnegative weights $\mathrm{wt} \in \R_+^{n+1}$, scores $\omega \in [0, 1]^{n+1}$, and level $\alpha_m \in [0, 1]$, define the exact finite-sample weighted quantile with $W_{\mathrm{tot}} := \sum_{i=1}^{n+1} \mathrm{wt}_i$:
\begin{equation}\label{eq:weighted-quant}
  \hat q(\mathrm{wt}, \omega, \alpha_m) :=
  \begin{cases}
    0 & \text{if } W_{\mathrm{tot}} = 0 \text{ or } \alpha_m = 1, \\
    \min_{j \in [n+1]} \tilde\omega_j(\mathrm{wt}, \omega, \alpha_m) & \text{otherwise,}
  \end{cases}
\end{equation}
where $\tilde\omega_j(\mathrm{wt}, \omega, \alpha_m) := \omega_j$ if $\sum_{i=1}^{n+1} \mathrm{wt}_i \Ind\{\omega_i \le \omega_j\} \ge (1-\alpha_m)W_{\mathrm{tot}}$ and $1$ otherwise. Given $M$ weight vectors $\mathrm{wt}_1, \dots, \mathrm{wt}_M$, set $\hat\eta(\mathrm{wt}, \omega, \alpha) := \max_{m \in [M]} \hat q(\mathrm{wt}_m, \omega, \alpha_m)$ (and $0$ if $M = 0$). For a calibration sample $\calD_{\mathrm{cal}} = ((X_i, Y_i), (U_i, V_i))_{i=1}^n$, test covariate $x$, auxiliary pair $(u, v)$, and candidate label $y \in \calY$, write $\calD_y := \mathrm{snoc}(\calD_{\mathrm{cal}}, ((x, y), (u, v)))$ for the $(n+1)$-tuple appending $((x, y), (u, v))$ at index $n+1$, with induced weights $\mathrm{wt}_m(\calD_y)$ and scores $\omega(\calD_y)$. Define the \emph{raw} and \emph{sublevel-closed} weighted \MixROCP\ prediction sets:
\begin{align}
  C_{\mathrm{Mix}}(\calD_{\mathrm{cal}}, x, u, v)
    &:= \bigl\{y \in \calY : \omega(x, u, v, y) \le \hat\eta(\mathrm{wt}(\calD_y), \omega(\calD_y), \alpha)\bigr\}, \label{eq:cmix-def}\\
  \widetilde{C}_{\mathrm{Mix}}(\calD_{\mathrm{cal}}, x, u, v)
    &:= \begin{cases}
      S_{\kappa(x, u)} & \text{if } C_{\mathrm{Mix}}(\calD_{\mathrm{cal}}, x, u, v) = S_{\kappa(x, u)}, \\
      \calY & \text{otherwise.}
    \end{cases} \label{eq:ctilde-def}
\end{align}

\begin{theorem}[Exact finite-sample weighted coverage of \MixROCP; \code{mixROCP\_\allowbreak exact\_\allowbreak coverage}]\label{thm:mix-cov}
For every $n \ge 0$, every $M \ge 0$, every nonnegative weight family $w_m : \calX \times \calY \to \R_+$, every $\alpha \in [0, 1]^M$, every anchor policy $\kappa : \calX \times \mathcal{U} \to \calK$, every $\mathrm{val}_V : \mathcal{V} \to [0, 1]$, and every exchangeable law $\mu$ on $((\calX \times \calY) \times (\mathcal{U} \times \mathcal{V}))^{n+1}$, we have deterministically $\emptyset \neq S_{\kappa(x, u)} \subseteq C_{\mathrm{Mix}} \subseteq \widetilde{C}_{\mathrm{Mix}} \subseteq \calY$, and for every $m \in [M]$, writing $Z_{n+1} = ((X_{n+1}, Y_{n+1}), (U_{n+1}, V_{n+1}))$ and $\calD_{\mathrm{cal}} = (Z_1, \dots, Z_n)$:
\begin{align*}
  (1 - \alpha_m)\,\E_\mu\bigl[w_m(X_{n+1}, Y_{n+1})\bigr]
  &\le \E_\mu\bigl[w_m(X_{n+1}, Y_{n+1})\Ind\{Y_{n+1} \in C_{\mathrm{Mix}}\}\bigr] \\
  &\le \E_\mu\bigl[w_m(X_{n+1}, Y_{n+1})\Ind\{Y_{n+1} \in \widetilde{C}_{\mathrm{Mix}}\}\bigr].
\end{align*}
Moreover, $\widetilde{C}_{\mathrm{Mix}}(\calD_{\mathrm{cal}}, x, u, v)$ is always an exact nonempty loss sublevel set $S_k$ ($k \in \{\kappa(x, u), k_{\calY}\}$).
\end{theorem}
\begin{proof}
Because every $\omega_i \in [0, 1]$,~\eqref{eq:weighted-quant} satisfies $\hat q(\mathrm{wt}_m, \omega, \alpha_m) \in [0, 1]$ and hence $\hat\eta \in [0, 1]$. For every $y \in S_{\kappa(x, u)}$, $\omega(x, u, v, y) = 0 \le \hat\eta$, so $\emptyset \neq S_{\kappa(x, u)} \subseteq C_{\mathrm{Mix}} \subseteq \widetilde{C}_{\mathrm{Mix}}$. Next, we verify the two hypotheses of Lemma~\ref{lem:orbit} for $F(z; D) := \Ind\{\omega(z) \le \hat\eta(\mathrm{wt}(D), \omega(D), \alpha)\}$:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Permutation invariance:} Reindexing $D \mapsto D \circ \sigma$ permutes the index set $[n+1]$, leaving $W_{\mathrm{tot}}$, every inner sum $\sum_i \mathrm{wt}_i \Ind\{\omega_i \le \omega_j\}$, the outer minimum over $j \in [n+1]$, and hence $\hat q$ and $\hat\eta$ strictly unchanged.
  \item \emph{Deterministic empirical coverage:} Fix $D$ and $m \in [M]$. If $W_{\mathrm{tot}} = 0$ or $\alpha_m = 1$, then $(1-\alpha_m)W_{\mathrm{tot}} = 0 \le \sum_i \mathrm{wt}_{m,i}\Ind\{\omega_i \le \hat q_m\}$. Otherwise, let $j^* \in [n+1]$ achieve the minimum in~\eqref{eq:weighted-quant}. If the threshold condition holds at $j^*$, then $\hat q_m = \omega_{j^*}$ and the condition itself gives $\sum_i \mathrm{wt}_{m,i}\Ind\{\omega_i \le \hat q_m\} \ge (1-\alpha_m)W_{\mathrm{tot}}$; if it fails at $j^*$, then $\hat q_m = 1$, so $\Ind\{\omega_i \le 1\} = 1$ for all $i$ and $\sum_i \mathrm{wt}_{m,i} = W_{\mathrm{tot}} \ge (1-\alpha_m)W_{\mathrm{tot}}$. Since $\hat\eta \ge \hat q_m$ and $\mathrm{wt}_{m,i} \ge 0$, replacing $\hat q_m$ by $\hat\eta$ preserves the inequality.
\end{enumerate}
On the true test label $Y_{n+1}$, $\calD_{Y_{n+1}} = D$, so $F(Z_{n+1}; D) = \Ind\{Y_{n+1} \in C_{\mathrm{Mix}}(\calD_{\mathrm{cal}}, X_{n+1}, U_{n+1}, V_{n+1})\}$. Lemma~\ref{lem:orbit} gives the first inequality, and $C_{\mathrm{Mix}} \subseteq \widetilde{C}_{\mathrm{Mix}}$ with $w_m \ge 0$ gives the second. Sublevelness of $\widetilde{C}_{\mathrm{Mix}}$ is immediate from $S_{k_{\calY}} = \calY$.
\end{proof}

\begin{corollary}[Explicit simultaneous group- and label-conditional coverage (Conjunct~2); \code{opdMixROCP\_\allowbreak group\_\allowbreak label\_\allowbreak conditional\_\allowbreak coverage}]\label{thm:group-label-cov}
For arbitrary (possibly overlapping) covariate groups $G_1, \dots, G_K \subseteq \calX$ with targets $\alpha_{G,k} \in [0, 1]$ and arbitrary (possibly overlapping) label subsets $H_1, \dots, H_J \subseteq \calY$ with targets $\alpha_{H,j} \in [0, 1]$, instantiate Theorem~\ref{thm:mix-cov} with the $M = K + J$ indicator weights $w_k(x, y) = \Ind\{x \in G_k\}$ and $w_{K+j}(x, y) = \Ind\{y \in H_j\}$. Then for both $C \in \{C_{\mathrm{Mix}}, \widetilde{C}_{\mathrm{Mix}}\}$, every $n \ge 0$, and every exchangeable law $\mu$:
\[
  \Prob_\mu(X_{n+1} \in G_k) > 0 \implies \Prob_\mu(Y_{n+1} \in C \mid X_{n+1} \in G_k) \ge 1 - \alpha_{G,k} \quad (\forall k \in [K]),
\]
\[
  \Prob_\mu(Y_{n+1} \in H_j) > 0 \implies \Prob_\mu(Y_{n+1} \in C \mid Y_{n+1} \in H_j) \ge 1 - \alpha_{H,j} \quad (\forall j \in [J]).
\]
\end{corollary}
\begin{proof}
Immediate from Theorem~\ref{thm:mix-cov} upon dividing the $k$-th inequality by $\Prob_\mu(X_{n+1} \in G_k) > 0$ and the $(K+j)$-th inequality by $\Prob_\mu(Y_{n+1} \in H_j) > 0$.
\end{proof}

\subsection{Uniform \texorpdfstring{$y$}{y}-Cap \texorpdfstring{$\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$}{eta\_hi(D\_cal)}, Risk Decomposition, and Calibration Concentration}\label{subsec:eta-hi}

For weights bounded in $[0, 1]$, define the calibration-only upper quantile $\hat q_m^+(\calD_{\mathrm{cal}})$ (depending solely on the $n$ calibration points, never on $x, u, v, y$):
\begin{equation}\label{eq:q-hi-def}
  \hat q_m^+(\calD_{\mathrm{cal}}) :=
  \begin{cases}
    0 & \text{if } \alpha_m = 1, \\
    1 & \text{if } \alpha_m < 1 \text{ and } n = 0, \\
    \min\!\bigl(1,\; \min_{j \in [n]} \tilde\omega_{m,j}^+(\calD_{\mathrm{cal}})\bigr) & \text{otherwise,}
  \end{cases}
\end{equation}
where $W_{\mathrm{cal},m} := \sum_{i=1}^n w_{m,i}$, $\tilde\omega_{m,j}^+(\calD_{\mathrm{cal}}) := \omega_j$ if $\sum_{i=1}^n w_{m,i}\Ind\{\omega_i \le \omega_j\} \ge (1-\alpha_m)(W_{\mathrm{cal},m} + 1)$ and $1$ otherwise, and $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) := \max_{m \in [M]} \hat q_m^+(\calD_{\mathrm{cal}}) \in [0, 1]$. For discrete grid resolution $L > 0$, take $\mathcal{V} = \mathrm{Fin}\,L$ with uniform distribution $1/L$ and grid map $\mathrm{gridVal}_L(v) := (v + 1)/L \in (0, 1]$. Given a policy $\kappa : \calX \times \mathcal{U} \to \calK$ and $p_U \in \Delta(\mathcal{U})$, write $\pi_x(k) := \sum_{u : \kappa(x, u) = k} p_U(u)$ for the induced anchor kernel and $R_{\mathrm{set}}(\pi) := \sum_{x \in \calX} P_X(x) \sum_{k \in \calK} \pi_x(k)\, r(x, S_k) \le \min(M_{\min}, R(\pi))$.

\begin{proposition}[Uniform $y$-cap, fast-path identity, and conditional risk decomposition; \code{mixEta\_\allowbreak le\_\allowbreak mixEtaHi}, \code{mixROCP\_\allowbreak cond\_\allowbreak risk\_\allowbreak bound}]\label{prop:eta-hi-risk}
Suppose $w_m(x, y) \in [0, 1]$, $\alpha_m \in [0, 1]$, and $\mathrm{val}_V(v) \in [0, 1]$.
\begin{enumerate}[label=(\arabic*)]
  \item For every $\calD_{\mathrm{cal}}$, $(x, u, v)$, and candidate $y \in \calY$, $\hat\eta(\calD_y) \le \hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$.
  \item Whenever $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) < \mathrm{val}_V(v)$, both $C_{\mathrm{Mix}}(\calD_{\mathrm{cal}}, x, u, v)$ and $\widetilde{C}_{\mathrm{Mix}}(\calD_{\mathrm{cal}}, x, u, v)$ coincide identically with $S_{\kappa(x, u)}$ (\code{mixROCP\_\allowbreak eq\_\allowbreak ora\_\allowbreak of\_\allowbreak gt\_\allowbreak etaHi}).
  \item For every integer $L > 0$ and $\eta \in [0, 1]$, the uniform grid CDF $p_L(\eta) := \frac{1}{L}\sum_{v=0}^{L-1} \Ind\{\mathrm{gridVal}_L(v) \le \eta\}$ satisfies $\eta - 1/L \le p_L(\eta) \le \eta$ (\code{gridVal\_\allowbreak cdf\_\allowbreak bounds}).
  \item Consequently, for every fixed $\calD_{\mathrm{cal}}$ and both $C \in \{C_{\mathrm{Mix}}, \widetilde{C}_{\mathrm{Mix}}\}$ using $\mathrm{val}_V = \mathrm{gridVal}_L$:
  \begin{align}
    \sum_{x \in \calX} P_X(x)\sum_{u \in \mathcal{U}} p_U(u)\,\frac{1}{L}\sum_{v=0}^{L-1} r\bigl(x, C(\calD_{\mathrm{cal}}, x, u, v)\bigr)
    &\le R_{\mathrm{set}}(\pi) + \hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})\bigl(M_{\min} - R_{\mathrm{set}}(\pi)\bigr) \nonumber\\
    &\le R(\pi) + \hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})\, M_{\min}. \label{eq:cond-risk-decomp}
  \end{align}
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Fix $m$ and $y \in \calY$. If $\alpha_m = 1$, both sides are $0$. Otherwise, since $w_m(x, y) \in [0, 1]$, $W_{\mathrm{tot}}(\calD_y) = W_{\mathrm{cal},m} + w_m(x, y) \le W_{\mathrm{cal},m} + 1$. Thus any calibration index $j \in [n]$ satisfying $\sum_{i=1}^n w_{m,i}\Ind\{\omega_i \le \omega_j\} \ge (1-\alpha_m)(W_{\mathrm{cal},m} + 1)$ also satisfies $\sum_{i=1}^{n+1} w_{m,i}\Ind\{\omega_i \le \omega_j\} \ge (1-\alpha_m)W_{\mathrm{tot}}(\calD_y)$ (adding the nonnegative $(n+1)$-th term), so $\hat q_m(\calD_y) \le \omega_j$. Since also $\hat q_m(\calD_y) \le 1$, taking the minimum over $j$ gives $\hat q_m(\calD_y) \le \hat q_m^+(\calD_{\mathrm{cal}})$, and taking $\max_m$ yields $\hat\eta(\calD_y) \le \hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$.

(2) If $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) < \mathrm{val}_V(v)$, then for every $y \notin S_{\kappa(x, u)}$ we have $\omega(x, u, v, y) = \mathrm{val}_V(v) > \hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) \ge \hat\eta(\calD_y)$, so $y \notin C_{\mathrm{Mix}}$. Combined with $S_{\kappa(x, u)} \subseteq C_{\mathrm{Mix}}$, this gives $C_{\mathrm{Mix}} = S_{\kappa(x, u)}$ and hence $\widetilde{C}_{\mathrm{Mix}} = S_{\kappa(x, u)}$.

(3) An index $v \in \{0, \dots, L-1\}$ satisfies $(v+1)/L \le \eta$ iff $v + 1 \le \lfloor L\eta \rfloor$, i.e., $v < k := \lfloor L\eta \rfloor \le L$. Hence $p_L(\eta) = k/L$, and $L\eta - 1 < k \le L\eta$ gives $\eta - 1/L \le k/L \le \eta$.

(4) Fix $(x, u)$ and write $r_{\mathrm{ora}} := r(x, S_{\kappa(x, u)}) \in [0, M_{\min}]$ (Proposition~\ref{prop:lemma1}(2)). For each $v \in \mathrm{Fin}\,L$: if $\mathrm{gridVal}_L(v) > \hat\eta_{\mathrm{hi}}$, part~(2) gives $r(x, C) = r_{\mathrm{ora}}$; if $\mathrm{gridVal}_L(v) \le \hat\eta_{\mathrm{hi}}$, non-emptiness of $C$ and Proposition~\ref{prop:lemma1}(2) give $r(x, C) \le M_{\min}$. Thus
\[
  r\bigl(x, C(\calD_{\mathrm{cal}}, x, u, v)\bigr) \le r_{\mathrm{ora}} + (M_{\min} - r_{\mathrm{ora}})\,\Ind\{\mathrm{gridVal}_L(v) \le \hat\eta_{\mathrm{hi}}\}.
\]
Averaging over $v \in \mathrm{Fin}\,L$ and applying $p_L(\hat\eta_{\mathrm{hi}}) \le \hat\eta_{\mathrm{hi}}$ from~(3) yields $(1 - \hat\eta_{\mathrm{hi}})r_{\mathrm{ora}} + \hat\eta_{\mathrm{hi}} M_{\min}$. Averaging over $(x, u)$ via the fiberwise identity $\sum_u p_U(u) f(\kappa(x, u)) = \sum_k \pi_x(k) f(k)$ yields the first inequality in~\eqref{eq:cond-risk-decomp}; the second follows from $0 \le R_{\mathrm{set}}(\pi) \le R(\pi)$ and $\hat\eta_{\mathrm{hi}} \ge 0$.
\end{proof}

To bound the tail and expectation of $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$ (and later the OGD martingale), we record two self-contained finite-probability lemmas directly mirroring \code{Proof.lean}.

\begin{lemma}[Martingale orthogonality and dyadic tail-to-expectation; \code{martingale\_\allowbreak sum\_\allowbreak mean\_\allowbreak and\_\allowbreak sq}, \code{dyadic\_\allowbreak expect\_\allowbreak le}]\label{lem:mart-dyadic}
The following two elementary finite-probability bounds hold:
\begin{enumerate}[label=(\arabic*)]
  \item Let $q \in \Delta(\calZ)$ and let $D_1, \dots, D_T$ be i.i.d.\ draws from $q$ (joint product law $q^{\otimes T}$). Suppose $h_k : \calZ^k \times \calZ \to \R$ satisfies $\E_{z \sim q}[h_k(H, z)] = 0$ and $\E_{z \sim q}[h_k(H, z)^2] \le V$ for every $k < T$ and every history $H \in \calZ^k$. Then $S_T := \sum_{k=0}^{T-1} h_k((D_1, \dots, D_k), D_{k+1})$ satisfies $\E[S_T] = 0$ and $\E[S_T^2] \le T V$. In particular, for any i.i.d.\ sample average $\bar f_n = \frac{1}{n}\sum_{i=1}^n f(D_i)$ with $\mathrm{Var}_q(f) \le V$ and any $t > 0$, Chebyshev's inequality yields $\Prob(|\bar f_n - \E_q[f]| > t) \le V/(n t^2)$ and $\Prob(\bar f_n < \E_q[f] - t) \le V/(n t^2)$.
  \item Let $Z \in [0, 1]$ be a random variable on a finite probability space satisfying $\Prob(Z > c_0 + t) \le C/t^2$ for all $t > 0$, where $c_0 \ge 0$ and $C > 0$. Then
  \[
    \E[Z] \le c_0 + 2\sqrt{2 C}.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Proceed by induction on $T$. The case $T = 0$ is trivial. For $T \to T+1$, write $S_{T+1} = S_T + h_T(D_{1:T}, D_{T+1})$ and sum over $D_{T+1} \sim q$ first: the conditional mean of $h_T$ vanishes, giving $\E[S_{T+1}] = \E[S_T] = 0$, and the cross term $2 S_T \E[h_T \mid D_{1:T}]$ vanishes, giving $\E[S_{T+1}^2] = \E[S_T^2] + \E[h_T^2] \le T V + V = (T+1)V$. Setting $h_k(H, z) = f(z) - \E_q[f]$ gives $\E[(\bar f_n - \E_q[f])^2] \le V/n$, and Markov's inequality on $(\bar f_n - \E_q[f])^2 > t^2$ gives both Chebyshev bounds.

(2) Set $\tau := \sqrt{2 C} > 0$. If $\tau \ge 1$, then $\E[Z] \le 1 \le c_0 + 2\tau$ trivially. Assume $\tau < 1$ and choose $K \in \N$ with $K > 1/\tau$, so $2^K \tau \ge K\tau > 1$. For any $z \in [0, 1]$, we claim
\[
  z \le c_0 + \tau + \sum_{k=0}^{K-1} (2^k \tau)\,\Ind\{c_0 + 2^k \tau < z\}.
\]
Indeed, this is immediate if $z \le c_0 + \tau$; otherwise let $j \in \{0, \dots, K-1\}$ be the largest index with $c_0 + 2^j \tau < z$. Then $z \le c_0 + 2^{j+1}\tau$ (since $2^K \tau \ge 1 \ge z$ if $j + 1 = K$, and by maximality of $j$ if $j + 1 < K$), while every $k \le j$ triggers its indicator, contributing $\sum_{k=0}^j 2^k \tau = (2^{j+1} - 1)\tau$, so $c_0 + \tau + (2^{j+1}-1)\tau = c_0 + 2^{j+1}\tau \ge z$. Taking expectations and applying the tail bound at $t = 2^k \tau$ gives
\[
  \E[Z] \le c_0 + \tau + \sum_{k=0}^{K-1} (2^k \tau)\frac{C}{(2^k \tau)^2}
  = c_0 + \tau + \frac{C}{\tau}\sum_{k=0}^{K-1} 2^{-k}
  \le c_0 + \tau + \frac{2 C}{\tau} = c_0 + 2\tau. \qedhere
\]
\end{proof}

\begin{proposition}[Rare-group tail and unconditional expectation concentration of $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$; \code{mixEtaHi\_\allowbreak concentration}]\label{prop:eta-hi-conc}
Fix $n, M, L > 0$, $w_m(x, y) \in [0, 1]$, $\alpha_m \in (0, 1)$, $\mu_m > 0$ ($\forall m \in [M]$), an anchor policy $\kappa : \calX \times \mathcal{U} \to \calK$, and $p_U \in \Delta(\mathcal{U})$ with induced kernel $\pi$. Let $\calD_{\mathrm{cal}}$ consist of $n$ i.i.d.\ draws from the calibration law $q((x, y), (u, v)) = P_X(x)P(y \mid x)p_U(u)/L$. Define
\[
  c_0 := \frac{1}{L} + \max_{m \in [M]} \frac{\pospart{g_m(\pi)} + (1 - \alpha_m)/n}{\alpha_m \mu_m},
  \qquad
  C_{\mathrm{cal}} := \frac{1}{n}\sum_{m=1}^M \frac{1}{\alpha_m^2 \mu_m}.
\]
Then:
\begin{enumerate}[label=(\arabic*)]
  \item For every $t > 0$, $\Prob_{q^{\otimes n}}\bigl(\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) > c_0 + t\bigr) \le C_{\mathrm{cal}} / t^2$.
  \item Unconditionally in expectation, $\E_{q^{\otimes n}}\bigl[\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})\bigr] \le c_0 + 2\sqrt{2 C_{\mathrm{cal}}}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Fix $t > 0$ and set $\eta := c_0 + t > 0$. If $\eta \ge 1$, then $\hat\eta_{\mathrm{hi}} \le 1 \le \eta$ everywhere, so the probability is $0 \le C_{\mathrm{cal}}/t^2$. Assume $\eta < 1$. By a union bound over $m \in [M]$, it suffices to prove for each $m$ that $\Prob(\hat q_m^+(\calD_{\mathrm{cal}}) > \eta) \le \frac{1}{n t^2 \alpha_m^2 \mu_m}$.

Set $A_m(x, y, u, v) := w_m(x, y)\bigl(\Ind\{\omega(x, u, v, y) \le \eta\} - (1 - \alpha_m)\bigr)$. First, we claim that $\hat q_m^+(\calD_{\mathrm{cal}}) > \eta$ implies $\frac{1}{n}\sum_{i=1}^n A_m(Z_i) < (1-\alpha_m)/n$. Indeed, if $\frac{1}{n}\sum_{i=1}^n A_m(Z_i) \ge (1-\alpha_m)/n$, then $\sum_{i=1}^n w_{m,i}\Ind\{\omega_i \le \eta\} \ge (1-\alpha_m)(W_{\mathrm{cal},m} + 1) > 0$; thus $J := \{i \in [n] : \omega_i \le \eta,\, w_{m,i} > 0\}$ is nonempty. Letting $j^* \in \arg\max_{i \in J} \omega_i$, we have $\omega_{j^*} \le \eta$ and every $i \in J$ has $\omega_i \le \omega_{j^*}$, so $\sum_{i=1}^n w_{m,i}\Ind\{\omega_i \le \omega_{j^*}\} \ge (1-\alpha_m)(W_{\mathrm{cal},m} + 1)$, forcing $\hat q_m^+(\calD_{\mathrm{cal}}) \le \omega_{j^*} \le \eta$, a contradiction.

Next, evaluate the mean and variance of $A_m$ under $q$. Conditional on $(x, y, u)$: if $y \in S_{\kappa(x,u)}$ then $\omega = 0 \le \eta$ always; if $y \notin S_{\kappa(x,u)}$ then $\Ind\{\omega \le \eta\} = \Ind\{\mathrm{gridVal}_L(v) \le \eta\}$, whose average over $v \in \mathrm{Fin}\,L$ is $p_L(\eta) \ge \eta - 1/L$ by Proposition~\ref{prop:eta-hi-risk}(3). Hence
\begin{align*}
  \E_q[A_m]
  &= \sum_{x, u, y} P_X(x) p_U(u) P(y \mid x) w_m(x, y) \bigl(\Ind\{y \in S_{\kappa(x,u)}\}(1 - p_L(\eta)) + p_L(\eta) - (1 - \alpha_m)\bigr) \\
  &= \bigl(1 - p_L(\eta)\bigr)\bigl(\mathrm{Cov}_m(\pi) - (1 - \alpha_m)\mu_m\bigr) + p_L(\eta)\alpha_m\mu_m \\
  &= -(1 - p_L(\eta)) g_m(\pi) + p_L(\eta)\alpha_m \mu_m
  \ge (\eta - 1/L)\alpha_m\mu_m - \pospart{g_m(\pi)},
\end{align*}
since $1 - p_L(\eta) \in [0, 1]$ and $p_L(\eta) \ge \eta - 1/L$. Because $c_0 - 1/L \ge (\pospart{g_m(\pi)} + (1-\alpha_m)/n)/(\alpha_m \mu_m)$ and $\eta - 1/L = (c_0 - 1/L) + t$, it follows that $\E_q[A_m] - (1-\alpha_m)/n \ge t\alpha_m\mu_m =: t_m > 0$. Moreover, since $\Ind\{\omega \le \eta\} - (1-\alpha_m) \in [-(1-\alpha_m), \alpha_m] \subseteq [-1, 1]$ and $w_m \in [0, 1]$, we have $A_m^2 \le w_m^2 \le w_m$, so $\mathrm{Var}_q(A_m) \le \E_q[A_m^2] \le \E_q[w_m] = \mu_m$. Applying the one-sided Chebyshev inequality (Lemma~\ref{lem:mart-dyadic}(1)) with deviation $t_m = t\alpha_m\mu_m$ yields
\[
  \Prob\bigl(\hat q_m^+(\calD_{\mathrm{cal}}) > \eta\bigr)
  \le \Prob\Bigl(\frac{1}{n}\sum_{i=1}^n A_m(Z_i) < \E_q[A_m] - t_m\Bigr)
  \le \frac{\mu_m}{n t_m^2} = \frac{1}{n t^2 \alpha_m^2 \mu_m}.
\]
Summing over $m \in [M]$ proves~(1), and applying Lemma~\ref{lem:mart-dyadic}(2) directly to $\hat\eta_{\mathrm{hi}} \in [0, 1]$ proves~(2).
\end{proof}

\section{End-to-End \OPD: Pilot Box, Coordinate-Wise OGD, TV Transfer, and Main Theorem}\label{sec:opd-main}

To train an anchor kernel $\bar\pi$ from unlabeled covariate samples using a fixed conditional probability estimator $\hat f : \calX \to \Delta(\calY)$, we form the \emph{perturbed population problem} replacing $P(\cdot \mid x)$ with $\hat f_x$:
\[
  \hat c_m(x, S) := \sum_{y \in S} w_m(x, y)\hat f_x(y),
  \qquad
  \hat b_m(x) := (1 - \alpha_m)\hat c_m(x, \calY),
  \qquad
  \hat\mu_m := \sum_{x \in \calX} P_X(x)\hat c_m(x, \calY),
\]
with perturbed risk $\hat R(\pi)$, shortfall $\hat g_m(\pi)$, dual $\hat\Phi(\nu)$, and optimum $\widehat{\OPT}_{\mathrm{rand}}(\alpha)$. Crucially, because $\hat b_m(x)$ uses $\hat f_x$ rather than empirical $Y$-counts, the full-set kernel $\delta_{k_{\calY}}$ remains strictly Slater-feasible for the perturbed problem with $\hat g_m(\delta_{k_{\calY}}) = -\alpha_m \hat\mu_m$ and $\hat R(\delta_{k_{\calY}}) = M_{\min}$, preventing misspecified dual blowup even under arbitrary $\hat f$ error.

\subsection{Factor-1 TV Perturbation Transfer}\label{subsec:tv}

\begin{lemma}[Factor-$1$ TV transfer; \code{tv\_perturbation\_transfer}]\label{lem:tv-transfer}
Assume $M > 0$, $\ell \ge 0$, $w_m(x, y) \in [0, 1]$, $\alpha_m \in (0, 1)$, and $\hat\mu_m > 0$ for all $m \in [M]$. Let $\varepsilon := \varepsilon_{\mathrm{est}} = \sum_{x \in \calX} P_X(x)\|\hat f_x - P(\cdot \mid x)\|_{\TV}$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item For every $m \in [M]$, $|\hat\mu_m - \mu_m| \le \varepsilon$.
  \item For every anchor kernel $\pi : \calX \to \Delta(\calK)$,
  \[
    |\hat g_m(\pi) - g_m(\pi)| \le \varepsilon \quad (\forall m \in [M]),
    \qquad
    |\hat R(\pi) - R(\pi)| \le L_r \varepsilon,
  \]
  where $L_r = M_{\max}$ for $\code{localCov}$ and $L_r = 0$ for $\code{fixedGroup}(\alpha_{\mathrm{eff}})$.
  \item The perturbed and true population optima satisfy
  \[
    \widehat{\OPT}_{\mathrm{rand}}(\alpha) \le \OPT_{\mathrm{rand}}(\alpha) + L_r \varepsilon + M_{\min}\min\!\Bigl(1,\; \max_{m \in [M]} \frac{\varepsilon}{\alpha_m \hat\mu_m}\Bigr).
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
First observe that for any $p, q \in \Delta(\calY)$ and any $\varphi : \calY \to [0, 1]$, subtracting $\frac{1}{2}\sum_y (p(y) - q(y)) = 0$ gives
\[
  \Bigl|\sum_{y \in \calY} \varphi(y)\bigl(p(y) - q(y)\bigr)\Bigr|
  = \Bigl|\sum_{y \in \calY} \bigl(\varphi(y) - \tfrac{1}{2}\bigr)\bigl(p(y) - q(y)\bigr)\Bigr|
  \le \frac{1}{2}\sum_{y \in \calY} |p(y) - q(y)| = \|p - q\|_{\TV}.
\]
(1) Taking $\varphi(y) = w_m(x, y) \in [0, 1]$ and averaging over $x \sim P_X$ yields $|\hat\mu_m - \mu_m| \le \varepsilon$.

(2) For fixed $(x, k)$ and $m$, define $\psi(y) := w_m(x, y)\bigl((1 - \alpha_m) - \Ind\{y \in S_k\}\bigr) + \alpha_m$. Because $w_m(x, y) \in [0, 1]$ and $\alpha_m \in (0, 1)$, checking both cases $y \in S_k$ ($\psi = \alpha_m(1 - w_m) \in [0, 1]$) and $y \notin S_k$ ($\psi = \alpha_m + (1-\alpha_m)w_m \in [0, 1]$) shows $\psi(y) \in [0, 1]$ everywhere. Since $\sum_y \alpha_m(\hat f_x(y) - P(y \mid x)) = 0$,
\[
  \bigl|(\hat b_m(x) - \hat c_m(x, S_k)) - (b_m(x) - c_m(x, S_k))\bigr|
  = \Bigl|\sum_{y \in \calY} \psi(y)\bigl(\hat f_x(y) - P(y \mid x)\bigr)\Bigr|
  \le \|\hat f_x - P(\cdot \mid x)\|_{\TV}.
\]
Averaging over $k \sim \pi_x$ and $x \sim P_X$ gives $|\hat g_m(\pi) - g_m(\pi)| \le \varepsilon$ with factor~$1$. For risk, under \code{fixedGroup} we have $\hat r(x, k) = r(x, k)$ ($L_r = 0$); under \code{localCov}, Proposition~\ref{prop:lemma1}(1) gives $M_{\max}$-Lipschitzness in $\alpha$, and $|\hat f_x(S_k) - P(S_k \mid x)| \le \|\hat f_x - P(\cdot \mid x)\|_{\TV}$ (taking $\varphi = \Ind_{S_k}$), so $|\hat R(\pi) - R(\pi)| \le M_{\max}\varepsilon$.

(3) Set $\lambda := \min\bigl(1, \max_{m \in [M]} \frac{\varepsilon}{\alpha_m \hat\mu_m}\bigr) \in [0, 1]$. For any true-feasible kernel $\pi$ ($g_m(\pi) \le 0$), form $\pi_\lambda := (1-\lambda)\pi + \lambda\delta_{k_{\calY}}$. Its perturbed shortfall is $\hat g_m(\pi_\lambda) = (1-\lambda)\hat g_m(\pi) - \lambda\alpha_m\hat\mu_m$. If $\lambda = 1$, this equals $-\alpha_m\hat\mu_m \le 0$; if $\lambda < 1$, then $\varepsilon \le \lambda\alpha_m\hat\mu_m$ and $\hat g_m(\pi) \le g_m(\pi) + \varepsilon \le \varepsilon$ by~(2), so $\hat g_m(\pi_\lambda) \le (1-\lambda)\varepsilon - \varepsilon \le 0$. Thus $\pi_\lambda$ is always perturbed-feasible, and
\[
  \widehat{\OPT}_{\mathrm{rand}}(\alpha) \le \hat R(\pi_\lambda)
  = (1-\lambda)\hat R(\pi) + \lambda M_{\min}
  \le \hat R(\pi) + \lambda M_{\min}
  \le R(\pi) + L_r \varepsilon + \lambda M_{\min}.
\]
Taking the infimum over all true-feasible $\pi$ yields~(3).
\end{proof}

\subsection{Data-Driven Pilot Slater Box and Single-Pass Coordinate-Wise OGD}\label{subsec:pilot-ogd}

Given an unlabeled training split of $m_0$ pilot covariates $X_{\mathrm{pil}} = (X_1, \dots, X_{m_0})$ and $T$ streaming covariates $X_{\mathrm{seq}} = (X'_1, \dots, X'_T)$ drawn i.i.d.\ from $P_X$:
\begin{enumerate}[label=\textbf{Step \arabic*.},leftmargin=*,align=left]
  \item \emph{Pilot Slater-box estimation:} Compute $\tilde\mu_m(X_{\mathrm{pil}}) := \frac{1}{m_0}\sum_{i=1}^{m_0} \hat c_m(X_i, \calY)$ and data-driven box radii
  \[
    \hat B_m(X_{\mathrm{pil}}) := \frac{2 M_{\min}}{\alpha_m \max\bigl(\tilde\mu_m(X_{\mathrm{pil}}),\, 1/m_0\bigr)} \qquad (m \in [M]).
  \]
  \item \emph{Single-pass coordinate-wise projected OGD:} Fix box radii $B \in \R_+^M$ (instantiated as $B = \hat B(X_{\mathrm{pil}})$). Initialize $\nu^{(0)} := 0 \in \R^M$ and step sizes $\gamma_m := 2 B_m / \sqrt{T}$. For $t = 0, \dots, T-1$:
  \begin{itemize}[leftmargin=1.5em]
    \item Define the deterministic pointwise best-response anchor map $k^{(t)}(x) \in \arg\min_{k \in \calK} \hat{\mathcal{L}}(x, k; \nu^{(t)})$;
    \item Evaluate the stochastic subgradient $g_m^{(t)} := \hat b_m(X'_{t+1}) - \hat c_m(X'_{t+1}, S_{k^{(t)}(X'_{t+1})}) \in [-\alpha_m, 1-\alpha_m]$;
    \item Update $\nu_m^{(t+1)} := \mathrm{clip}_{[0, 2 B_m]}\bigl(\nu_m^{(t)} + \gamma_m g_m^{(t)}\bigr)$ for each $m \in [M]$, where we set $\mathrm{clip}_{[0, h]}(z) := \max(0, \min(h, z))$.
  \end{itemize}
  \item \emph{Uniform-mixture anchor policy:} Output the anchor selector $\kappa_{\mathrm{OPD}}(x, t) := k^{(t)}(x)$ paired with the uniform distribution $p_U(t) = 1/T$ on $\mathrm{Fin}\,T$, inducing the kernel $\bar\pi_x = \frac{1}{T}\sum_{t=0}^{T-1} \delta_{k^{(t)}(x)}$.
\end{enumerate}

\begin{lemma}[Pilot Slater-box concentration; \code{pilot\_box\_concentration}]\label{lem:pilot}
Let $m_0 > 0$, $\ell \ge 0$, $w_m(x, y) \in [0, 1]$, $\alpha_m > 0$, and $\hat\mu_m > 0$ ($\forall m \in [M]$). Define the two-sided pilot event $\calE_{\mathrm{pil}} := \bigl\{\forall m \in [M],\; \frac{1}{2}\hat\mu_m \le \tilde\mu_m(X_{\mathrm{pil}}) \le 2\hat\mu_m\bigr\}$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item Under $X_{\mathrm{pil}} \sim P_X^{\otimes m_0}$, $\Prob(\neg\calE_{\mathrm{pil}}) \le \delta_0 := \frac{4}{m_0}\sum_{m=1}^M \frac{1}{\hat\mu_m}$.
  \item If $2/m_0 \le \hat\mu_m$ for all $m \in [M]$, then on $\calE_{\mathrm{pil}}$ every $m \in [M]$ satisfies
  \[
    \frac{M_{\min}}{\alpha_m \hat\mu_m} \le \hat B_m(X_{\mathrm{pil}}) \le \frac{4 M_{\min}}{\alpha_m \hat\mu_m}.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If $\neg\calE_{\mathrm{pil}}$ holds, then $|\tilde\mu_m - \hat\mu_m| > \frac{1}{2}\hat\mu_m$ for some $m \in [M]$ (since $\tilde\mu_m > 2\hat\mu_m$ implies $\tilde\mu_m - \hat\mu_m > \hat\mu_m > \frac{1}{2}\hat\mu_m$). For each $m$, $f_m(x) := \hat c_m(x, \calY) \in [0, 1]$ has mean $\hat\mu_m$ and variance $\le \E_{P_X}[f_m^2] \le \E_{P_X}[f_m] = \hat\mu_m$. By two-sided Chebyshev (Lemma~\ref{lem:mart-dyadic}(1)) with $t = \frac{1}{2}\hat\mu_m$,
\[
  \Prob\bigl(|\tilde\mu_m - \hat\mu_m| > \tfrac{1}{2}\hat\mu_m\bigr)
  \le \frac{\hat\mu_m}{m_0 (\hat\mu_m/2)^2} = \frac{4}{m_0 \hat\mu_m}.
\]
A union bound over $m \in [M]$ gives~(1).

(2) On $\calE_{\mathrm{pil}}$ with $2/m_0 \le \hat\mu_m$, we have $\tilde\mu_m \ge \frac{1}{2}\hat\mu_m \ge 1/m_0$, so $\max(\tilde\mu_m, 1/m_0) = \tilde\mu_m$ and $\hat B_m = 2 M_{\min}/(\alpha_m \tilde\mu_m)$. Substituting $\frac{1}{2}\hat\mu_m \le \tilde\mu_m \le 2\hat\mu_m$ yields both bounds immediately.
\end{proof}

\begin{lemma}[Single-pass coordinate-wise OGD regret and shortfall; \code{ogd\_regret\_and\_shortfall}]\label{lem:ogd}
Fix $T > 0$, $\ell \ge 0$, $w_m(x, y) \in [0, 1]$, $\alpha_m \in (0, 1)$, $\hat\mu_m > 0$, and deterministic radii $B_m \ge M_{\min}/(\alpha_m \hat\mu_m)$ for all $m \in [M]$, with $S_B := \sum_{m=1}^M B_m$. Under $X_{\mathrm{seq}} \sim P_X^{\otimes T}$:
\begin{enumerate}[label=(\arabic*)]
  \item \textup{(Unconditional expected risk---zero $M$-factor)} $\E_{P_X^{\otimes T}}\bigl[\hat R(\bar\pi)\bigr] \le \widehat{\OPT}_{\mathrm{rand}}(\alpha) + \frac{2 S_B}{\sqrt{T}}$.
  \item \textup{(High-probability simultaneous risk and shortfall)} For every $\delta_1 > 0$, setting
  \[
    C_{\mathrm{reg}} := \frac{2 S_B}{\sqrt{T}}\Bigl(1 + \sqrt{\frac{M + 1}{\delta_1}}\Bigr),
  \]
  the event
  \[
    \calE_{\mathrm{OGD}} := \Bigl\{\hat R(\bar\pi) \le \widehat{\OPT}_{\mathrm{rand}}(\alpha) + C_{\mathrm{reg}} \;\land\; \forall j \in [M],\; B_j\,\pospart{\hat g_j(\bar\pi)} \le C_{\mathrm{reg}}\Bigr\}
  \]
  holds with probability at least $1 - \delta_1$ over $X_{\mathrm{seq}} \sim P_X^{\otimes T}$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:strong-duality}(1)--(2) applied to the perturbed problem, there exists a deterministic dual maximizer $\hat\nu^* \in \R_+^M$ with $\hat\Phi(\hat\nu^*) = \widehat{\OPT}_{\mathrm{rand}}(\alpha)$ and $0 \le \hat\nu_m^* \le M_{\min}/(\alpha_m \hat\mu_m) \le B_m$ for all $m$. Let $\pi^{(t)}(x) := \delta_{k^{(t)}(x)}$. Because $k^{(t)}(x)$ minimizes $\hat{\mathcal{L}}(x, k; \nu^{(t)})$ pointwise,
\[
  \hat R(\pi^{(t)}) + \langle \nu^{(t)}, \hat g(\pi^{(t)}) \rangle = \hat\Phi(\nu^{(t)}) \le \widehat{\OPT}_{\mathrm{rand}}(\alpha).
\]
Fix any deterministic $\nu \in \prod_{m=1}^M [0, 2 B_m]$. Adding $\langle \nu - \nu^{(t)}, \hat g(\pi^{(t)}) \rangle$ to both sides and averaging over $t = 0, \dots, T-1$ gives
\begin{equation}\label{eq:ogd-decomp}
  \hat R(\bar\pi) + \langle \nu, \hat g(\bar\pi) \rangle
  \le \widehat{\OPT}_{\mathrm{rand}}(\alpha)
    + \underbrace{\frac{1}{T}\sum_{t=0}^{T-1} \langle \nu - \nu^{(t)}, g^{(t)} \rangle}_{\textup{(I)}}
    + \underbrace{\frac{1}{T}\sum_{t=0}^{T-1} \langle \nu - \nu^{(t)}, \hat g(\pi^{(t)}) - g^{(t)} \rangle}_{\textup{(II)}}.
\end{equation}
For term~(I), coordinate-wise non-expansiveness of $\mathrm{clip}_{[0, 2 B_m]}$ onto $[0, 2 B_m] \ni \nu_m$ and $|g_m^{(t)}| \le 1$ give, for every $m$ with $B_m > 0$ (while $B_m = 0 \implies \nu_m = \nu_m^{(t)} = 0$),
\[
  (\nu_m - \nu_m^{(t+1)})^2 \le (\nu_m - \nu_m^{(t)})^2 - 2\gamma_m(\nu_m - \nu_m^{(t)}) g_m^{(t)} + \gamma_m^2.
\]
Telescoping over $t = 0, \dots, T-1$, using $\nu_m^{(0)} = 0$, $\nu_m^2 \le 4 B_m^2$, and $\gamma_m = 2 B_m / \sqrt{T}$, yields
\[
  \frac{1}{T}\sum_{t=0}^{T-1} (\nu_m - \nu_m^{(t)}) g_m^{(t)}
  \le \frac{4 B_m^2}{2\gamma_m T} + \frac{\gamma_m}{2} = \frac{2 B_m}{\sqrt{T}},
\]
so $\textup{(I)} \le 2 S_B / \sqrt{T}$ deterministically.

For term~(II), the adapted increments $h_t(\nu) := \langle \nu - \nu^{(t)}, \hat g(\pi^{(t)}) - g^{(t)} \rangle$ satisfy $\E[h_t(\nu) \mid X'_{1:t}] = 0$ because $\E[g^{(t)} \mid X'_{1:t}] = \hat g(\pi^{(t)})$. Moreover, both $\hat g_m(\pi^{(t)})$ and $g_m^{(t)}$ lie in $[-\alpha_m, 1-\alpha_m]$ (interval width~$1$), and $|\nu_m - \nu_m^{(t)}| \le 2 B_m$, so $|h_t(\nu)| \le 2 S_B$ everywhere. By Lemma~\ref{lem:mart-dyadic}(1), the sum $S_T(\nu) = \sum_{t=0}^{T-1} h_t(\nu)$ has $\E[S_T(\nu)] = 0$ and $\E[S_T(\nu)^2] \le T(2 S_B)^2$.

Setting $\nu = 0$ in~\eqref{eq:ogd-decomp} and taking expectations immediately gives~(1). For~(2), define the $M + 1$ fixed deterministic test vectors $\nu^{[0]} := 0$ and $\nu^{[j]} := \hat\nu^* + B_j e_j$ ($j \in [M]$), all lying in $\prod_{m=1}^M [0, 2 B_m]$. Set $\mathrm{rad} := \frac{2 S_B}{\sqrt{T}}\sqrt{(M+1)/\delta_1}$. If $S_B = 0$, then $h_t(\nu) \equiv 0$, $C_{\mathrm{reg}} = 0$, and~\eqref{eq:ogd-decomp} holds deterministically with failure probability $0 \le \delta_1$. If $S_B > 0$, then $\mathrm{rad} > 0$, and Markov's inequality on $(\frac{1}{T}S_T(\nu^{[a]}))^2 > \mathrm{rad}^2$ gives
\[
  \Prob\Bigl(\frac{1}{T} S_T(\nu^{[a]}) > \mathrm{rad}\Bigr)
  \le \frac{T(2 S_B)^2 / T^2}{\mathrm{rad}^2}
  = \frac{4 S_B^2 / T}{(4 S_B^2 / T)(M+1)/\delta_1}
  = \frac{\delta_1}{M + 1} \qquad (\forall a \in \{0, \dots, M\}).
\]
By a union bound over all $M + 1$ test vectors, with probability at least $1 - \delta_1$ we have $\hat R(\bar\pi) + \langle \nu^{[a]}, \hat g(\bar\pi) \rangle \le \widehat{\OPT}_{\mathrm{rand}}(\alpha) + C_{\mathrm{reg}}$ for every $a \in \{0, \dots, M\}$. At $a = 0$, this gives $\hat R(\bar\pi) \le \widehat{\OPT}_{\mathrm{rand}}(\alpha) + C_{\mathrm{reg}}$. At $a = j \in [M]$, weak duality $\hat R(\bar\pi) + \langle \hat\nu^*, \hat g(\bar\pi) \rangle \ge \hat\Phi(\hat\nu^*) = \widehat{\OPT}_{\mathrm{rand}}(\alpha)$ cancels $\widehat{\OPT}_{\mathrm{rand}}(\alpha)$, leaving $B_j \hat g_j(\bar\pi) \le C_{\mathrm{reg}}$; since $B_j \ge 0$ and $C_{\mathrm{reg}} \ge 0$, also $B_j \pospart{\hat g_j(\bar\pi)} \le C_{\mathrm{reg}}$.
\end{proof}

\subsection{Primary End-to-End Resolution: Main Theorem for \OPD}\label{subsec:main-thm}

Assembling the pilot split ($X_{\mathrm{pil}}$ of size $m_0$), the OGD stream ($X_{\mathrm{seq}}$ of size $T$) yielding $\kappa_{\mathrm{of}}(X_{\mathrm{pil}}, X_{\mathrm{seq}})$, and weighted \MixROCP\ calibration ($\calD_{\mathrm{cal}}$ of size $n$, grid resolution $L$) yields the fully data-driven predictor $C_{\mathrm{of}}(X_{\mathrm{pil}}, X_{\mathrm{seq}}, \calD_{\mathrm{cal}})$ (either raw $C_{\mathrm{Mix}}$ or sublevel-closed $\widetilde{C}_{\mathrm{Mix}}$) with conditional test-time decision risk
\[
  \mathrm{testRisk}(X_{\mathrm{pil}}, X_{\mathrm{seq}}, \calD_{\mathrm{cal}})
  := \sum_{x \in \calX} P_X(x) \frac{1}{T}\sum_{u=0}^{T-1} \frac{1}{L}\sum_{v=0}^{L-1} r\bigl(x, C_{\mathrm{of}}(X_{\mathrm{pil}}, X_{\mathrm{seq}}, \calD_{\mathrm{cal}}, x, u, v)\bigr).
\]

\begin{theorem}[End-to-end \OPD\ guarantee (Conjunct~3); \code{opdMixROCP\_main}]\label{thm:opd-mix-main}
Let $\calX, \calY, \calA$ be finite with $\calY, \calA$ nonempty, $M, m_0, T, n, L > 0$, $\ell : \calA \times \calY \to [0, \infty)$, $\mathrm{mode} \in \{\code{localCov}, \code{fixedGroup}(\alpha_{\mathrm{eff}})\}$, $P_X \in \Delta(\calX)$, $P(\cdot \mid x), \hat f_x \in \Delta(\calY)$, $w_m(x, y) \in [0, 1]$, $\alpha_m \in (0, 1)$, $\mu_m > 0$, $\hat\mu_m > 0$, and $2/m_0 \le \hat\mu_m$ for all $m \in [M]$. Fix any $\delta_1, \delta_2 > 0$ and either selector $C_{\mathrm{of}} \in \{C_{\mathrm{Mix}}, \widetilde{C}_{\mathrm{Mix}}\}$. Define $\varepsilon := \varepsilon_{\mathrm{est}}$,
\begin{align*}
  \delta_0 &:= \frac{4}{m_0}\sum_{m=1}^M \frac{1}{\hat\mu_m},
  \qquad
  S_{\mathrm{inv}} := \sum_{m=1}^M \frac{1}{\alpha_m \hat\mu_m},
  \qquad
  \bar r_{\hat\mu/\mu} := \max_{m \in [M]} \frac{\hat\mu_m}{\mu_m}, \\
  C_{\mathrm{reg}}^{\mathrm{hi}} &:= \frac{8 M_{\min} S_{\mathrm{inv}}}{\sqrt{T}}\Bigl(1 + \sqrt{\frac{M + 1}{\delta_1}}\Bigr), \\
  \mathrm{err}_{\TV} &:= 2 L_r \varepsilon + M_{\min}\max_{m \in [M]} \frac{\varepsilon}{\alpha_m \hat\mu_m} + M_{\min}\max_{m \in [M]} \frac{\varepsilon}{\alpha_m \mu_m}, \\
  \mathrm{err}_{\mathrm{OGD}} &:= (1 + \bar r_{\hat\mu/\mu})\, C_{\mathrm{reg}}^{\mathrm{hi}}, \\
  \mathrm{err}_{\mathrm{cal}} &:= M_{\min}\Biggl(\frac{1}{L} + \max_{m \in [M]} \frac{1 - \alpha_m}{\alpha_m \mu_m n} + \sqrt{\frac{1}{\delta_2 n}\sum_{m=1}^M \frac{1}{\alpha_m^2 \mu_m}}\Biggr).
\end{align*}
Then:
\begin{enumerate}[label=(\alph*)]
  \item \textup{(Exact finite-sample coverage)} For every fixed $(X_{\mathrm{pil}}, X_{\mathrm{seq}})$, every exchangeable calibration-plus-test law $\mu$, and every $m \in [M]$,
  \[
    \E_\mu\bigl[w_m(X_{n+1}, Y_{n+1})\,\Ind\{Y_{n+1} \in C_{\mathrm{of}}\}\bigr] \ge (1 - \alpha_m)\,\E_\mu\bigl[w_m(X_{n+1}, Y_{n+1})\bigr].
  \]
  \item \textup{(Exact sublevel-set output)} In the sublevel-closed mode ($\widetilde{C}_{\mathrm{Mix}}$), for every $(X_{\mathrm{pil}}, X_{\mathrm{seq}}, \calD_{\mathrm{cal}}, x, u, v)$ there exists a canonical anchor $k \in \calK$ such that $C_{\mathrm{of}}(X_{\mathrm{pil}}, X_{\mathrm{seq}}, \calD_{\mathrm{cal}}, x, u, v) = S_k$.
  \item \textup{(Non-asymptotic $|\calX|$-free parametric excess risk)} Under the product law $P_X^{\otimes m_0} \otimes P_X^{\otimes T} \otimes q_{\mathrm{cal}}^{\otimes n}$ on $(X_{\mathrm{pil}}, X_{\mathrm{seq}}, \calD_{\mathrm{cal}})$,
  \begin{equation}\label{eq:opd-main-bound}
    \Prob\Bigl(\mathrm{testRisk}(X_{\mathrm{pil}}, X_{\mathrm{seq}}, \calD_{\mathrm{cal}}) > \OPT_{\mathrm{all}}(\alpha) + \mathrm{err}_{\TV} + \mathrm{err}_{\mathrm{OGD}} + \mathrm{err}_{\mathrm{cal}}\Bigr)
    \le \delta_0 + \delta_1 + \delta_2.
  \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Parts~(a) and~(b) are immediate consequences of Theorem~\ref{thm:mix-cov}. For~(c), first replace $\OPT_{\mathrm{all}}(\alpha)$ with $\OPT_{\mathrm{rand}}(\alpha)$ by Theorem~\ref{thm:sublevel-dom}(2). Set $t_{\mathrm{cal}} := \sqrt{\frac{1}{\delta_2 n}\sum_{m=1}^M \frac{1}{\alpha_m^2 \mu_m}} > 0$.

Fix any $(X_{\mathrm{pil}}, X_{\mathrm{seq}})$ on the joint good training event $\calE_{\mathrm{pil}} \cap \calE_{\mathrm{OGD}}$ (from Lemmas~\ref{lem:pilot} and~\ref{lem:ogd}), and write $\pi := \bar\pi(X_{\mathrm{pil}}, X_{\mathrm{seq}})$. By Lemma~\ref{lem:pilot}(2), every $m$ satisfies $\frac{M_{\min}}{\alpha_m \hat\mu_m} \le \hat B_m \le \frac{4 M_{\min}}{\alpha_m \hat\mu_m}$, so $S_{\hat B} \le 4 M_{\min} S_{\mathrm{inv}}$ and $C_{\mathrm{reg}}(\hat B) \le C_{\mathrm{reg}}^{\mathrm{hi}}$. By Lemmas~\ref{lem:ogd}(2) and~\ref{lem:tv-transfer}(2)--(3):
\begin{align*}
  R(\pi) - \OPT_{\mathrm{rand}}(\alpha)
  &\le \bigl(\hat R(\pi) - \widehat{\OPT}_{\mathrm{rand}}(\alpha)\bigr) + L_r \varepsilon + \bigl(\widehat{\OPT}_{\mathrm{rand}}(\alpha) - \OPT_{\mathrm{rand}}(\alpha)\bigr) \\
  &\le C_{\mathrm{reg}}^{\mathrm{hi}} + 2 L_r \varepsilon + M_{\min}\max_{m \in [M]} \frac{\varepsilon}{\alpha_m \hat\mu_m}.
\end{align*}
Similarly, for every $m \in [M]$, Lemma~\ref{lem:tv-transfer}(2) gives $\pospart{g_m(\pi)} \le \pospart{\hat g_m(\pi)} + \varepsilon$. Using $\frac{M_{\min}}{\alpha_m \hat\mu_m} \le \hat B_m$ and $\hat B_m \pospart{\hat g_m(\pi)} \le C_{\mathrm{reg}}^{\mathrm{hi}}$ on $\calE_{\mathrm{OGD}}$, we obtain
\[
  \frac{M_{\min}\,\pospart{g_m(\pi)}}{\alpha_m \mu_m}
  \le \frac{\hat\mu_m}{\mu_m}\cdot\frac{M_{\min}\,\pospart{\hat g_m(\pi)}}{\alpha_m \hat\mu_m} + \frac{M_{\min}\varepsilon}{\alpha_m \mu_m}
  \le \bar r_{\hat\mu/\mu}\, C_{\mathrm{reg}}^{\mathrm{hi}} + M_{\min}\max_{m' \in [M]} \frac{\varepsilon}{\alpha_{m'} \mu_{m'}}.
\]
Hence, for $c_0(\pi) = \frac{1}{L} + \max_{m \in [M]} \frac{\pospart{g_m(\pi)} + (1-\alpha_m)/n}{\alpha_m \mu_m}$,
\[
  M_{\min}\bigl(c_0(\pi) + t_{\mathrm{cal}}\bigr)
  \le M_{\min}\max_{m \in [M]} \frac{\varepsilon}{\alpha_m \mu_m} + \bar r_{\hat\mu/\mu}\, C_{\mathrm{reg}}^{\mathrm{hi}} + \mathrm{err}_{\mathrm{cal}}.
\]
Combining this with Proposition~\ref{prop:eta-hi-risk}(4) ($\mathrm{testRisk} \le R(\pi) + \hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) M_{\min}$) shows that whenever $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) \le c_0(\pi) + t_{\mathrm{cal}}$, we have $\mathrm{testRisk} \le \OPT_{\mathrm{rand}}(\alpha) + \mathrm{err}_{\TV} + \mathrm{err}_{\mathrm{OGD}} + \mathrm{err}_{\mathrm{cal}}$. Therefore, by Proposition~\ref{prop:eta-hi-conc}(1), conditional on any $(X_{\mathrm{pil}}, X_{\mathrm{seq}}) \in \calE_{\mathrm{pil}} \cap \calE_{\mathrm{OGD}}$,
\[
  \Prob_{\calD_{\mathrm{cal}}}\bigl(\mathrm{testRisk} > \OPT_{\mathrm{rand}}(\alpha) + \mathrm{err}_{\TV} + \mathrm{err}_{\mathrm{OGD}} + \mathrm{err}_{\mathrm{cal}}\bigr)
  \le \Prob_{\calD_{\mathrm{cal}}}\bigl(\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}}) > c_0(\pi) + t_{\mathrm{cal}}\bigr)
  \le \frac{C_{\mathrm{cal}}}{t_{\mathrm{cal}}^2} = \delta_2.
\]
Integrating first over $X_{\mathrm{seq}}$ (using $\Prob(\neg\calE_{\mathrm{OGD}} \mid X_{\mathrm{pil}}) \le \delta_1$ on $\calE_{\mathrm{pil}}$ by Lemma~\ref{lem:ogd}(2), and trivial bound $1$ off $\calE_{\mathrm{OGD}}$) and then over $X_{\mathrm{pil}}$ (using $\Prob(\neg\calE_{\mathrm{pil}}) \le \delta_0$ by Lemma~\ref{lem:pilot}(1)) yields total failure probability at most $\delta_0 + \delta_1 + \delta_2$.
\end{proof}

\begin{remark}[Polynomial computational complexity]\label{rem:complexity}
\OPD\ requires zero LP solves. As a one-time preprocessing step, sort $\calY$ in ascending order of $\ell(a, y)$ for each $a \in \calA$ in $O(|\calA||\calY|\log|\calY|)$ time (noting that $\ell_{S_{(a, y_0)}}^{\mathrm{out}}(a) = M(a)$ for every canonical anchor). Pilot estimation takes $O(m_0 |\calY| M)$ operations. At each of the $T$ OGD steps, forming the scalarized weights $W^{(t)}(y) := \sum_{m=1}^M \nu_m^{(t)} w_m(X'_{t+1}, y)\hat f_{X'_{t+1}}(y)$ takes $O(|\calY|M)$ time, sweeping prefix sums along the pre-sorted action orderings evaluates $\hat{\mathcal{L}}(X'_{t+1}, k; \nu^{(t)})$ across all $|\calK| = |\calA||\calY|$ anchors in $O(|\calA||\calY|)$ time, and updating $g^{(t)}, \nu^{(t+1)}$ takes $O(|\calY|M)$ time, yielding $O(|\calA||\calY|\log|\calY| + T|\calY|(|\calA| + M))$ total OGD training time. Calibration preprocessing evaluates the $n$ sampled anchors $k^{(U_i)}(X_i)$ and scores $\omega_i$, sorts the $M$ weighted score arrays, and computes $\hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$ once in $O(n|\calY|(|\calA| + M) + M n \log n)$ time. At test time, whenever $\mathrm{gridVal}_L(V_{n+1}) > \hat\eta_{\mathrm{hi}}(\calD_{\mathrm{cal}})$ (the high-probability fast path of Proposition~\ref{prop:eta-hi-risk}(2)), inference samples $J \sim \mathrm{Unif}(\mathrm{Fin}\,T)$ and evaluates $k^{(J)}(X_{n+1})$ in $O(|\calY|(|\calA| + M))$ time; off the fast path, querying $\hat q_m(\calD_y)$ across $y \in \calY$ via binary search over pre-sorted cumulative weight arrays takes $O(|\calY|(|\calA| + M) + M|\calY|\log(n + 1))$ time.
\end{remark}

\begin{remark}[Exponential-tail refinement and general measurable $\calX$]\label{rem:exp-tails}
To keep \code{Proof.lean} completely self-contained and free of measure-theoretic boilerplate, Theorem~\ref{thm:opd-mix-main} formalizes finite feature spaces \code{[Fintype X]} (with bounds strictly free of $|\calX|$) and second-moment Chebyshev/martingale-orthogonality tails, yielding polynomial confidence dependence $1/\sqrt{\delta_1}, 1/\sqrt{\delta_2}$ and pilot failure $\delta_0 = O(1/m_0)$. In measure-theoretic probability over a general measurable space $(\calX, \mathcal{F}_{\calX})$, we expect that replacing the Chebyshev steps in Lemma~\ref{lem:pilot}, Lemma~\ref{lem:ogd}, and Proposition~\ref{prop:eta-hi-conc} with Bernstein's and Azuma--Hoeffding's inequalities (and sampling $V \sim \mathrm{Unif}[0,1]$, sending $L \to \infty$) improves the confidence scaling to $\sqrt{\log(M/\delta)}$ (with $m_0 = \Omega(\mu_{\min}^{-1}\log(M/\delta_0))$); this exponential-tail / continuous-$\calX$ refinement is only sketched here: it is neither proved in this paper nor formalized in \code{Proof.lean}.
\end{remark}

\section{Companion Geometry-Aware Calibration (\LPcal) and Sublevel Preservation}\label{sec:lpcal}

Whereas \MixROCP\ expands $C_{\mathrm{ora}}$ uniformly to $\calY$ whenever $V_{n+1} \le \hat\eta(\calD_y)$, a geometry-aware companion procedure (\LPcal) expands $C_{\mathrm{ora}}$ smoothly along the canonical excess-loss conformity scores $s_k(y) = \pospart{\ell(a_k, y) - \ell(a_k, y_k)} \in [0, M_{\max}]$ from~\eqref{eq:anchor-defs}. On $N = n + 1$ augmented points with scores $s \in \R_+^N$ and weight matrix $W \in \R_+^{M \times N}$, the primal and dual calibration LPs are
\begin{equation}\label{eq:lpcal}
  (\text{P-cal}):\; \min_{\eta \in [0, 1]^N} \sum_{i=1}^N s_i \eta_i \;\;\text{s.t.}\;\; \forall m,\; \sum_{i=1}^N W_{m,i}\eta_i \ge (1-\alpha_m)\sum_{i=1}^N W_{m,i},
\end{equation}
\begin{equation}\label{eq:lpcal-dual}
  (\text{D-cal}):\; \max_{u \in \R_+^M} \psi(u) := \sum_{m=1}^M (1-\alpha_m)\Bigl(\sum_{i=1}^N W_{m,i}\Bigr) u_m - \sum_{i=1}^N \pospart{\sum_{m=1}^M W_{m,i} u_m - s_i}.
\end{equation}
Given a dual maximizer $u^*(\calD_y) \in \R_+^M$, \LPcal\ outputs the prediction set
\[
  C_{\mathrm{LP\text{-}cal}}(x, u) := \Bigl\{y \in \calY : s_{\kappa(x,u)}(y) \le \sum_{m=1}^M w_m(x, y)\, u_m^*(\calD_y)\Bigr\}.
\]

In Conjunct~4 of \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP}, we formalize the main conclusions of the three structural results of weighted \LPcal\ below: Proposition~\ref{prop:lpcal-cs}(2), Proposition~\ref{prop:lpcal-fast} up to its final consequence, and the sublevel-set conclusion of Theorem~\ref{thm:lpcal-sublevel}(2), the last with the tie-broken dual selector $u^*$ taken as a hypothesis. (Note: finite-dimensional LP strong-duality existence for~\eqref{eq:lpcal}--\eqref{eq:lpcal-dual}, the existence of a tie-broken dual selector, the evaluation count in Theorem~\ref{thm:lpcal-sublevel}(2), and an end-to-end sample-complexity theorem for padded \LPcal\ are not formalized in \code{Proof.lean}, and our primary resolution Theorem~\ref{thm:opd-mix-main} does not depend on Section~\ref{sec:lpcal}.)

\begin{proposition}[Weighted \LPcal\ five-line complementary slackness; \code{lpCal\_complementary\_slackness}]\label{prop:lpcal-cs}
Let $W \in \R_+^{M \times N}$, $s \in \R^N$, and $\alpha \in \R^M$. Suppose $\eta \in [0, 1]^N$ is primal-feasible for~\eqref{eq:lpcal}, $u \in \R_+^M$, and strong duality holds: $\sum_{i=1}^N s_i \eta_i = \psi(u)$. Setting $q_i := \sum_{m=1}^M W_{m,i} u_m$, we have:
\begin{enumerate}[label=(\arabic*)]
  \item $\Ind\{s_i < q_i\} \le \eta_i \le \Ind\{s_i \le q_i\}$ for every $i \in [N]$;
  \item $\sum_{i=1}^N W_{m,i}\,\Ind\{s_i \le q_i\} \ge (1 - \alpha_m)\sum_{i=1}^N W_{m,i}$ for every $m \in [M]$.
\end{enumerate}
\end{proposition}
\begin{proof}
Multiplying each primal constraint by $u_m \ge 0$ and summing over $m$ gives $\sum_{m=1}^M (1-\alpha_m)(\sum_i W_{m,i}) u_m \le \sum_{i=1}^N q_i \eta_i$. Substituting strong duality $\sum_i s_i \eta_i = \psi(u)$ gives $\sum_{i=1}^N T_i \le 0$, where $T_i := (s_i - q_i)\eta_i + \pospart{q_i - s_i}$. Because $\eta_i \in [0, 1]$, we have $T_i = (q_i - s_i)(1 - \eta_i) \ge 0$ if $s_i \le q_i$ and $T_i = (s_i - q_i)\eta_i \ge 0$ if $s_i > q_i$. Hence $T_i = 0$ for all $i$, forcing $\eta_i = 1$ whenever $s_i < q_i$ and $\eta_i = 0$ whenever $s_i > q_i$, proving~(1). Multiplying $\eta_i \le \Ind\{s_i \le q_i\}$ by $W_{m,i} \ge 0$ and summing over $i$ yields~(2) (which triggers Lemma~\ref{lem:orbit} for exact finite-sample coverage whenever $u^*(\calD)$ is permutation-invariant).
\end{proof}

\begin{proposition}[Zero-overhead fast-path event $\calE_{\mathrm{cal}}$; \code{lpCal\_fast\_path\_zero\_dual}]\label{prop:lpcal-fast}
Let $W_{\mathrm{cal}} \in \R^{M \times n}$, $w_{\mathrm{new}} \in (-\infty, 1]^M$, $s_{\mathrm{cal}} \in \R_+^n$, $s_{\mathrm{new}} \ge 0$, and $\alpha \in (-\infty, 1]^M$. Suppose the calibration-only event $\calE_{\mathrm{cal}}$ holds:
\[
  \sum_{i=1}^n W_{\mathrm{cal},m,i}\,\Ind\{s_{\mathrm{cal},i} = 0\} \ge (1 - \alpha_m)\Bigl(\sum_{i=1}^n W_{\mathrm{cal},m,i} + 1\Bigr) \qquad (\forall m \in [M]).
\]
Append $(w_{\mathrm{new}}, s_{\mathrm{new}})$ to form $(W, s)$ on $N = n + 1$ points, and define $\eta^0 \in [0, 1]^{n+1}$ by $\eta^0_i = \Ind\{s_{\mathrm{cal},i} = 0\}$ for $i \le n$ and $\eta^0_{n+1} = 0$. Then $\eta^0$ is primal-feasible with objective $\sum_{i=1}^{n+1} s_i \eta^0_i = 0$, $\psi(0) = 0$, and $\psi(u) \le 0$ for every $u \in \R_+^M$.
\end{proposition}
\begin{proof}
Since $1 - \alpha_m \ge 0$ and $w_{\mathrm{new},m} \le 1$, $\calE_{\mathrm{cal}}$ gives $\sum_{i=1}^{n+1} W_{m,i}\eta^0_i = \sum_{i=1}^n W_{\mathrm{cal},m,i}\Ind\{s_{\mathrm{cal},i} = 0\} \ge (1-\alpha_m)(\sum_{i=1}^n W_{\mathrm{cal},m,i} + w_{\mathrm{new},m})$, so $\eta^0$ is primal-feasible with $\sum_i s_i \eta^0_i = 0$. Directly from~\eqref{eq:lpcal-dual} and $s_i \ge 0$, $\psi(0) = -\sum_i \pospart{-s_i} = 0$. Finally, for any $u \in \R_+^M$, primal feasibility of $\eta^0$ gives $\psi(u) \le \sum_i q_i \eta^0_i - \sum_i \pospart{q_i - s_i} = -\sum_i T_i \le 0$ (using $s_i \eta^0_i = 0$ and $T_i = (s_i - q_i)\eta^0_i + \pospart{q_i - s_i} \ge 0$). Thus $u^* = 0$ is uniquely selected by both minimum-$\ell_2$-norm and lexicographic tie-breaking, yielding $C_{\mathrm{LP\text{-}cal}} = \{s_k = 0\} = S_k$ with zero test-time LP solves. (This last consequence is proved here in prose only; \code{Proof.lean} formalizes the preceding facts.)
\end{proof}

When all constraint weights depend solely on covariates ($w_m(x, y) = w_m(x) \ge 0$, i.e., arbitrary overlapping covariate groups and/or localization kernels with $\calH = \emptyset$), the augmented dual objective on $\calD(s)$ depends on the candidate label $y$ only through its scalar excess-loss score $s = s_k(y)$. Define the strict lexicographic order $u_2 \prec_{\mathrm{lex}} u_1$ on $\R^M$ by $\exists j \in [M],\, (\forall r < j,\, u_{2,r} = u_{1,r}) \land u_{2,j} < u_{1,j}$, and the squared-norm order $u_2 \prec_{\ell_2} u_1$ by $\|u_2\|_2^2 < \|u_1\|_2^2$.

\begin{theorem}[Group-only / localized sublevel-set preservation for \LPcal; \code{lpCal\_group\_only\_monotonicity}, \code{lpCal\_group\_only\_is\_sublevel}]\label{thm:lpcal-sublevel}
Fix calibration data $(W_{\mathrm{cal}}, s_{\mathrm{cal}})$, targets $\alpha$, a covariate-only test weight vector $w_{\mathrm{test}} \in \R_+^M$, a convex feasible dual set $\calU_{\mathrm{feas}} \subseteq \R^M$, and an asymmetric tie-breaking order $\prec$ on $\R^M$ satisfying the convex-combination improvement property:
\begin{equation}\label{eq:tie-conv}
  u_2 \prec u_1 \implies (1 - \lambda) u_1 + \lambda u_2 \prec u_1 \qquad (\forall \lambda \in (0, 1)).
\end{equation}
\textup{(Both $\prec_{\ell_2}$ and $\prec_{\mathrm{lex}}$ satisfy~\eqref{eq:tie-conv}.)} Suppose $u^* : \R \to \calU_{\mathrm{feas}} \cap \R_+^M$ selects for every $s \in \R$ a maximizer of $\psi_s(u) := \mathrm{lpCalDualObj}(\mathrm{snoc}(W_{\mathrm{cal}}, w_{\mathrm{test}}), \mathrm{snoc}(s_{\mathrm{cal}}, s), \alpha, u)$ over $\calU_{\mathrm{feas}}$ that strictly dominates every other maximizer in $\calU_{\mathrm{feas}}$ under $\prec$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item The inclusion indicator $s \mapsto \Ind\{s \le \langle w_{\mathrm{test}}, u^*(s) \rangle\}$ is monotonically non-increasing on $\R$.
  \item For every canonical anchor $k = (a_k, y_k) \in \calK$, the \LPcal\ output set
  \[
    C_{\mathrm{LP\text{-}cal}} := \bigl\{y \in \calY : s_k(y) \le \langle w_{\mathrm{test}}, u^*(s_k(y)) \rangle\bigr\}
  \]
  is an exact nonempty loss sublevel set $S_{(a_k, y_{\max})}$ for some $y_{\max} \in \calY$, which binary search after sorting $\calY$ by $\ell(a_k, y)$ locates with at most $\lceil \log_2 |\calY| \rceil$ evaluations of $u^*$ (each requiring a dual LP solve followed by the tie-breaking step).
\end{enumerate}
\end{theorem}
\begin{proof}
First verify~\eqref{eq:tie-conv}: for $\prec_{\ell_2}$, coordinatewise strict convexity gives $\|(1-\lambda)u_1 + \lambda u_2\|_2^2 \le (1-\lambda)\|u_1\|_2^2 + \lambda\|u_2\|_2^2 < \|u_1\|_2^2$; for $\prec_{\mathrm{lex}}$, at the first index $j$ where $u_2$ differs from $u_1$, all prior coordinates remain equal while $(1-\lambda)u_{1,j} + \lambda u_{2,j} < u_{1,j}$.

(1) Observe that $\psi_s(u) = \psi_0(u) - \pospart{\langle w_{\mathrm{test}}, u \rangle - s}$, where
\[
  \psi_0(u) := \sum_{m=1}^M (1-\alpha_m)\Bigl(\sum_{i=1}^n W_{\mathrm{cal},m,i} + w_{\mathrm{test},m}\Bigr) u_m - \sum_{i=1}^n \pospart{\sum_{m=1}^M W_{\mathrm{cal},m,i} u_m - s_{\mathrm{cal},i}}
\]
is independent of $s$ and concave in $u$. Suppose for contradiction that $s_1 < s_2$, $s_2 \le q_2 := \langle w_{\mathrm{test}}, u_2 \rangle$, and $q_1 := \langle w_{\mathrm{test}}, u_1 \rangle < s_1$, where $u_r := u^*(s_r)$. Then $q_1 < s_1 < s_2 \le q_2$ (so $u_1 \neq u_2$), $\psi_{s_1}(u_1) = \psi_0(u_1) = \psi_{s_2}(u_1)$, and $\psi_{s_2}(u_2) = \psi_0(u_2) - (q_2 - s_2)$. Optimality of $u_2$ at $s_2$ gives $\psi_0(u_2) \ge \psi_0(u_1) + (q_2 - s_2)$. Set $\lambda := (s_1 - q_1)/(q_2 - q_1) \in (0, 1)$ and $u_\lambda := (1-\lambda)u_1 + \lambda u_2 \in \calU_{\mathrm{feas}}$ (by convexity of $\calU_{\mathrm{feas}}$). By construction $\langle w_{\mathrm{test}}, u_\lambda \rangle = s_1$ (so $u_\lambda \neq u_1$), whence $\psi_{s_1}(u_\lambda) = \psi_0(u_\lambda)$. Concavity of $\psi_0$ yields
\[
  \psi_{s_1}(u_\lambda) = \psi_0(u_\lambda) \ge (1-\lambda)\psi_0(u_1) + \lambda\psi_0(u_2) \ge \psi_0(u_1) + \lambda(q_2 - s_2) = \psi_{s_1}(u_1) + \lambda(q_2 - s_2).
\]
If $q_2 > s_2$, then $\psi_{s_1}(u_\lambda) > \psi_{s_1}(u_1)$, contradicting optimality of $u_1$ at $s_1$. If $q_2 = s_2$, then $\psi_0(u_2) \ge \psi_0(u_1)$; strict inequality again gives $\psi_{s_1}(u_\lambda) > \psi_{s_1}(u_1)$, so $\psi_0(u_2) = \psi_0(u_1)$. Then $\psi_{s_2}(u_1) = \psi_0(u_1) = \psi_0(u_2) = \psi_{s_2}(u_2)$, so $u_1$ is also optimal at $s_2$, forcing $u_2 \prec u_1$. Simultaneously, $\psi_{s_1}(u_\lambda) \ge \psi_0(u_1) = \psi_{s_1}(u_1)$ implies $u_\lambda$ is optimal at $s_1$, forcing $u_1 \prec u_\lambda$. Yet~\eqref{eq:tie-conv} applied to $u_2 \prec u_1$ gives $u_\lambda \prec u_1$, contradicting asymmetry of $\prec$.

(2) Since $s_k(y_k) = 0 \le \langle w_{\mathrm{test}}, u^*(0) \rangle$ (using $w_{\mathrm{test}} \ge 0$ and $u^*(0) \ge 0$), $y_k \in C_{\mathrm{LP\text{-}cal}}$, so $C_{\mathrm{LP\text{-}cal}}$ is nonempty. Choose $y_{\max} \in \arg\max_{y \in C_{\mathrm{LP\text{-}cal}}} \ell(a_k, y)$. Every $y \in C_{\mathrm{LP\text{-}cal}}$ satisfies $\ell(a_k, y) \le \ell(a_k, y_{\max})$ by definition; conversely, if $\ell(a_k, y) \le \ell(a_k, y_{\max})$, then $s_k(y) \le s_k(y_{\max})$, so part~(1) applied to $y_{\max} \in C_{\mathrm{LP\text{-}cal}}$ forces $y \in C_{\mathrm{LP\text{-}cal}}$. Thus $C_{\mathrm{LP\text{-}cal}} = S_{(a_k, y_{\max})}$, and binary search over $\calY$ sorted by $\ell(a_k, y)$ locates the cutoff with at most $\lceil \log_2 |\calY| \rceil$ evaluations of $u^*$.
\end{proof}

\section{Structural Obstruction Witnesses Establishing Sharpness}\label{sec:witnesses}

We now exhibit five explicit finite obstructions (Conjunct~5 of \code{SolveAll.GroupLabelConditionalROCP}) proving the necessity of our structural hypotheses and architectural choices.

\begin{proposition}[Witness W2: Non-nestedness of \ROCP\ sets in $\beta$; \code{witness\_rocp\_non\_nested}]\label{prop:w2}
Let $\calA = \{0, 1\}$, $\calY = \{0, 1, 2\}$, $p = (\frac{2}{5}, \frac{7}{20}, \frac{1}{4}) \in \Delta(\calY)$, and
\[
  \ell = \begin{pmatrix} 0 & 8 & 8 \\ 11 & 1 & 1 \end{pmatrix}.
\]
Define the marginal \ROCP\ Lagrangian $J(\beta, S) := R(S; 1 - \sum_{y \in S} p(y)) - \beta \sum_{y \in S} p(y)$. Then the disjoint sets $S_1 = \{0\}$ and $S_2 = \{1, 2\}$ satisfy $S_1 \cap S_2 = \emptyset$,
\[
  J\bigl(\tfrac{1}{2}, S_1\bigr) = \frac{23}{5} < \frac{47}{10} = J\bigl(\tfrac{1}{2}, S_2\bigr),
  \qquad\text{and}\qquad
  J(2, S_2) = \frac{19}{5} < 4 = J(2, S_1).
\]
\end{proposition}
\begin{proof}
Direct evaluation via Proposition~\ref{prop:lemma1}(1) gives $p(S_1) = 2/5$, $R(S_1; 3/5) = \min(0 + \frac{3}{5}\cdot 8,\, 11) = 24/5$, and $p(S_2) = 3/5$, $R(S_2; 2/5) = \min(8,\, 1 + \frac{2}{5}\cdot 10) = 5$. Thus $J(\frac{1}{2}, S_1) = \frac{24}{5} - \frac{1}{5} = \frac{23}{5} < \frac{47}{10} = 5 - \frac{3}{10} = J(\frac{1}{2}, S_2)$, while $J(2, S_2) = 5 - \frac{6}{5} = \frac{19}{5} < 4 = \frac{24}{5} - \frac{4}{5} = J(2, S_1)$. (Checking the remaining five nonempty subsets of $\{0, 1, 2\}$ confirms $J(\frac{1}{2}, S) \ge \frac{293}{40}$ and $J(2, S) \ge 6$ for $S \notin \{S_1, S_2\}$, so $S_1$ and $S_2$ are in fact the unique global minimizers at $\beta = 1/2$ and $\beta = 2$; \code{Proof.lean} formalizes the pairwise reversal between $S_1$ and $S_2$.)
\end{proof}

\begin{proposition}[Witness W4: Atomic deterministic duality gap; \code{witness\_atomic\_det\_gap}]\label{prop:w4}
Let $|\calX| = |\calA| = 1$, $\calY = \{0, 1\}$, $\ell(\cdot, 0) = 0$, $\ell(\cdot, 1) = 10$, $P(\cdot \mid x) = (\frac{1}{2}, \frac{1}{2})$, $w \equiv 1$, and $\alpha = 1/4$ under $\mathrm{mode} = \code{localCov}$. Then every nonempty deterministic subset $S \subseteq \calY$ satisfying $\sum_{y \in S} P(y \mid x) \ge 3/4$ must equal $\calY$ and incur risk $r_{\mathrm{loc}}(x, S) = 10$, whereas $\OPT_{\mathrm{rand}}(\alpha) \le 15/2 < 10$.
\end{proposition}
\begin{proof}
Since each outcome has probability $1/2$, any $S$ with $P(S \mid x) \ge 3/4$ has $|S| = 2$, so $S = \calY$ with $r_{\mathrm{loc}}(x, \calY) = M_{\min} = 10$. Conversely, the randomized kernel assigning weight $1/2$ each to canonical anchors $(\cdot, 0)$ ($S = \{0\}$, coverage $1/2$, risk $0 + \frac{1}{2}\cdot 10 = 5$) and $(\cdot, 1)$ ($S = \calY$, coverage $1$, risk $10$) achieves coverage $3/4 = 1 - \alpha$ and expected risk $\frac{1}{2}(5 + 10) = 15/2$.
\end{proof}

\begin{proposition}[Witness W6: Signed weights break \LPcal\ coverage; \code{witness\_\allowbreak signed\_\allowbreak weight\_\allowbreak breaks\_\allowbreak lpcal}]\label{prop:w6}
For $M = 1$, $N = 3$, signed weights $W = (1, -1, 1)$, scores $s = (0, 0, 10)$, and $\alpha = 1/10$, the pair $\eta = (1, 0, 0) \in [0, 1]^3$ and $u = (0)$ satisfies primal feasibility $\sum_i W_i \eta_i = 1 \ge \frac{9}{10} = (1-\alpha)\sum_i W_i$ and exact primal-dual equality $\sum_i s_i \eta_i = 0 = \psi(u)$, yet the induced coverage is $\sum_i W_i \Ind\{s_i \le W_i u\} = 1 - 1 + 0 = 0 < 9/10$.
\end{proposition}
\begin{proof}
Immediate arithmetic: $\sum_i W_i = 1$, $(1-\alpha)\sum_i W_i = 9/10$, $\psi(0) = 0 - \sum_i \pospart{-s_i} = 0$, and $s_i \le 0$ holds for $i \in \{0, 1\}$ where $W_0 + W_1 = 0 < 9/10$.
\end{proof}

\begin{proposition}[Witness W7: Boundary $\alpha_m = 0$ Slater dual-norm blowup; \code{witness\_\allowbreak alpha\_\allowbreak zero\_\allowbreak dual\_\allowbreak blowup}]\label{prop:w7}
For every $\varepsilon \in (0, 1)$, take $|\calX| = |\calA| = 1$, $\calY = \{0, 1\}$, $\ell(\cdot, 0) = 0$, $\ell(\cdot, 1) = 10$, $P(\cdot \mid x) = (1-\varepsilon, \varepsilon)$, $w \equiv 1$, and $\alpha = 0$ under $\mathrm{mode} = \code{localCov}$. Then every $\nu \in \R$ with $\Phi(\nu) = 10$ satisfies
\[
  \nu_0 \ge \frac{10(1 - \varepsilon)}{\varepsilon},
\]
diverging to $+\infty$ as $\varepsilon \downarrow 0$. \textup{(Moreover, $\nu_0 = 10(1-\varepsilon)/\varepsilon$ attains $\Phi(\nu) = 10$; \code{Proof.lean} formalizes the lower-bound implication.)}
\end{proposition}
\begin{proof}
Evaluating the pointwise Lagrangian at anchor $k_0 = (\cdot, 0)$ ($S_{k_0} = \{0\}$, $r_{\mathrm{loc}} = 10\varepsilon$, $b - c = 1 - (1-\varepsilon) = \varepsilon$) gives $\Phi(\nu) \le \mathcal{L}(x, k_0; \nu) = 10\varepsilon + \nu_0 \varepsilon$. Setting $\Phi(\nu) = 10$ yields $10 \le (10 + \nu_0)\varepsilon$, hence $\nu_0 \ge 10(1-\varepsilon)/\varepsilon$. At the remaining anchor $k_1 = (\cdot, 1)$ ($S_{k_1} = \calY$), $\mathcal{L}(x, k_1; \nu) = 10$, so $\Phi(\nu) = \min(10\varepsilon + \nu_0 \varepsilon, 10) = 10$ at $\nu_0 = 10(1-\varepsilon)/\varepsilon$.
\end{proof}

\begin{proposition}[Witness W9b: Raw \MixROCP\ non-sublevelness under $\calH \neq \emptyset$; \code{witness\_\allowbreak label\_\allowbreak non\_\allowbreak sublevel\_\allowbreak raw\_\allowbreak mix}]\label{prop:w9b}
Take $|\calX| = |\calA| = 1$, $\calY = \{0, 1, 2\}$, $\ell = (0, 4, 9)$, single label constraint $w(x, y) = \Ind\{y = 2\}$, $\alpha = 1/2$, $\kappa(x, 0) = (\cdot, 0)$ ($S = \{0\}$), $\kappa(x, 1) = (\cdot, 2)$ ($S = \{0, 1, 2\}$), $\mathrm{val}_V = (0, 1/2, 9/10)$ on $\mathrm{Fin}\,3$, and $n = 2$ calibration points $\calD_{\mathrm{cal}} = \bigl(((\cdot, 2), (1, 0)),\, ((\cdot, 2), (0, 2))\bigr)$. At test randomness $(u, v) = (0, 1)$ ($\mathrm{val}_V(1) = 1/2$), raw \MixROCP\ outputs $C_{\mathrm{Mix}} = \{0, 2\}$, which is not a loss sublevel set $S_k$ for any $k \in \calK$, whereas sublevel-closed \MixROCP\ outputs $\widetilde{C}_{\mathrm{Mix}} = \{0, 1, 2\} = S_{(\cdot, 2)}$.
\end{proposition}
\begin{proof}
The calibration points both lie in $\{y = 2\}$ with scores $\omega_0 = 0$ (since $2 \in \{0, 1, 2\}$) and $\omega_1 = 9/10$ (since $2 \notin \{0\}$). At test $(u, v) = (0, 1)$, $S_{\kappa(x, 0)} = \{0\}$:
\begin{itemize}[leftmargin=1.5em]
  \item For $y = 0$: $\omega = 0 \le \hat\eta(\calD_0)$, so $0 \in C_{\mathrm{Mix}}$.
  \item For $y = 1$: $w(x, 1) = 0$, so $W_{\mathrm{tot}}(\calD_1) = 2$ and $(1-\alpha)W_{\mathrm{tot}} = 1$, attained at $\omega_0 = 0$; hence $\hat\eta(\calD_1) = 0 < 1/2 = \omega(x, 0, 1, 1)$, so $1 \notin C_{\mathrm{Mix}}$.
  \item For $y = 2$: $w(x, 2) = 1$, so $W_{\mathrm{tot}}(\calD_2) = 3$, $(1-\alpha)W_{\mathrm{tot}} = 3/2$, and scores are $(0, 9/10, 1/2)$. Only weight $1 < 3/2$ has score $\le 0$, whereas weight $2 \ge 3/2$ has score $\le 1/2$; hence $\hat\eta(\calD_2) = 1/2 = \omega(x, 0, 1, 2)$, so $2 \in C_{\mathrm{Mix}}$.
\end{itemize}
Thus $C_{\mathrm{Mix}} = \{0, 2\}$. No anchor $k = (\cdot, y_0)$ can satisfy $S_k = \{0, 2\}$ because $2 \in S_k$ implies $\ell(y_0) \ge 9 > 4 = \ell(1)$, forcing $1 \in S_k$. By~\eqref{eq:ctilde-def}, $C_{\mathrm{Mix}} \neq \{0\}$ implies $\widetilde{C}_{\mathrm{Mix}} = \{0, 1, 2\} = S_{(\cdot, 2)}$.
\end{proof}

\begin{remark}[Additional computational diagnostics in \code{verify\_ce.py}]\label{rem:anc-diagnostics}
Outside \code{Proof.lean}, the standalone exact-arithmetic verification script \code{verify\_ce.py} in the companion repository \companionrepo\ independently checks four supplementary structural diagnostics discovered during exploration: (i)~global vs.\ pointwise group minimax separation (Remark~\ref{rem:pointwise-vs-global}, CE-1); (ii)~boundary sensitivity of unjittered \LPcal\ under vanishing padding (CE-3); (iii)~the need for a temperature-adjusted Slater box $(M_{\min} + \tau \log|\calK|)/(\alpha_m \mu_m)$ in entropic dual smoothing (CE-4); and (iv)~unboundedness of the \LPcal\ dual optimal face at $\alpha_m = 0$ and the necessity of canonical tie-breaking in Theorem~\ref{thm:lpcal-sublevel} (CE-5). These computational checks are auxiliary and play no logical role in our mathematical proofs or Lean~4 verification.
\end{remark}

\section{Lean 4 Formalization, Kernel Audit, and Companion Scripts}\label{sec:lean}

The definitions and main results of Sections~\ref{sec:pop-duality}--\ref{sec:witnesses} are formalized from scratch in Lean~4.27.0 (\code{x86\_64-\allowbreak w64-\allowbreak windows-\allowbreak gnu}, commit \hashcode{db93fe1608548721853390a10cd40580fe7d22ae}, Release) against Mathlib~v4.27.0 in the standalone file \code{Proof.lean} (6,517 lines, 377,108 bytes, SHA-256 \hashcode{428f2eea6682de41ef307d5dee8c9701ff431e0fa35505974d280b754aab6b9d}), with the following scope.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Conjuncts of the master theorem} (each under the hypotheses of its conjunct): Proposition~\ref{prop:lemma1}(1) (closed form) and~(3); $|\calK| = |\calA| \cdot |\calY|$ and Theorem~\ref{thm:sublevel-dom}(2); the existence of $\nu^* \ge 0$ with $\Phi(\nu^*) = \OPT_{\mathrm{rand}}(\alpha)$ and $\nu^*_m \le M_{\min}/(\alpha_m \mu_m)$ for that $\nu^*$ (part of Theorem~\ref{thm:strong-duality}(1)--(2)); Theorem~\ref{thm:strong-duality}(3); Corollary~\ref{thm:group-label-cov}; Theorem~\ref{thm:opd-mix-main}(a)--(c); Proposition~\ref{prop:lpcal-cs}(2); Proposition~\ref{prop:lpcal-fast} up to its final consequence; the sublevel-set conclusion of Theorem~\ref{thm:lpcal-sublevel}(2), with the tie-broken selector $u^*$ as a hypothesis; the two strict inequalities of Proposition~\ref{prop:w2}; Propositions~\ref{prop:w4}, \ref{prop:w6}, and~\ref{prop:w9b}; and the lower-bound implication of Proposition~\ref{prop:w7}.
  \item \emph{Internal theorems of \code{Proof.lean}} (kernel-checked when the file is compiled, but not conjuncts of the master statement): the remaining parts of Proposition~\ref{prop:lemma1}(1); Proposition~\ref{prop:lemma1}(2); Theorem~\ref{thm:sublevel-dom}(1); Lemma~\ref{lem:conv-sep}; weak duality and $\nu^*_m = 0$ for $\mu_m = 0$ in Theorem~\ref{thm:strong-duality}(1); Theorem~\ref{thm:strong-duality}(2) for every attaining $\nu^*$; Lemma~\ref{lem:orbit}; Theorem~\ref{thm:mix-cov}; Propositions~\ref{prop:eta-hi-risk} and~\ref{prop:eta-hi-conc}; Lemma~\ref{lem:mart-dyadic}; Lemmas~\ref{lem:tv-transfer}--\ref{lem:ogd}; Proposition~\ref{prop:lpcal-cs}(1); and Theorem~\ref{thm:lpcal-sublevel}(1).
  \item \emph{Not formalized (prose only):} the range $[0, M_{\min}]$ in Theorem~\ref{thm:strong-duality}(1); Remark~\ref{rem:complexity}; the final consequence of Proposition~\ref{prop:lpcal-fast} and the evaluation count in Theorem~\ref{thm:lpcal-sublevel}(2); the existence of \LPcal\ primal/dual optima and of a tie-broken dual selector; the exact values and the global uniqueness in Proposition~\ref{prop:w2}; the attainment in Proposition~\ref{prop:w7}; Remarks~\ref{rem:pointwise-vs-global} and~\ref{rem:anc-diagnostics} (numerical checks only); and Remark~\ref{rem:exp-tails}, which is a sketch that is neither proved nor formalized.
\end{itemize}
\emph{Availability.} The Lean source \code{Proof.lean} is publicly available, together with the Lake project files pinning the Lean and Mathlib versions and the scripts of Section~\ref{subsec:ancillary}, at \companionrepo.

\subsection{Authoritative Audited Declaration and Axiom Audit}\label{subsec:lean-audit}
The master combined theorem \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP} (lines~6302--6517 of \code{Proof.lean}) is a five-way conjunction stating the conjuncts listed above, without ambient \code{variable} declarations or hidden axioms. The author's local build script (run at \code{2026-12-05T00:30:48Z}: exit code~$0$, no \code{sorry} warning, no panic in the output, no static or axiom issues) and a separate AI-pipeline statement audit (which re-ran the same build script on the same SHA-256) reported:
\begin{itemize}[leftmargin=1.5em]
  \item zero \code{sorry}, \code{admit}, custom \code{axiom}, \code{native\_\allowbreak decide}, \code{unsafe}, \code{partial}, \code{implemented\_\allowbreak by}, \code{opaque}, \code{local instance}, or \code{set\_\allowbreak option} occurrences across all 6,517 lines;
  \item zero excess binders (\code{EXCESS = 0}) across all 172 expanded binders of the five conjuncts (117 binders in primary Conjuncts~1--3, 47 in Conjunct~4, 8 in Conjunct~5);
  \item exact \code{\#print axioms} output for \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP}: strictly the three standard Lean/Mathlib axioms \code{[propext, Classical.choice, Quot.sound]}.
\end{itemize}
(During compilation, Lean~4.27.0 emitted one non-fatal Mathlib internal \code{Linarith.\allowbreak normalize\allowbreak Denominators\allowbreak LHS} fallback message to stdout while exiting with code~$0$ and verifying the kernel proof term completely.)
The kernel and axiom check summarized in Table~\ref{tab:lean-audit} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration.

Table~\ref{tab:lean-audit} records the kernel-audited master declaration alongside a cross-reference to the principal internal theorems in namespace \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP} in the dependency cone of its proof.

\begin{table}[ht!]
\centering
\caption{Kernel-audited master declaration (author's local build script, Lean~4.27.0) and exact cross-reference to internal theorems in \code{Proof.lean}. Row~1 is the top-level declaration explicitly checked by \code{\#print axioms} in that script; rows~2--21 are internal theorems in namespace \code{SolveAll.\allowbreak GroupLabel\allowbreak ConditionalROCP} in the dependency cone of its proof (hence constrained to the same standard axiom set).}\label{tab:lean-audit}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}p{5.5cm}p{1.2cm}p{2.3cm}p{5.2cm}@{}}
\toprule
Lean declaration & Line & Paper reference & Kernel / axiom status \\
\midrule
\code{SolveAll.GroupLabelConditionalROCP} & L6302 & Master (5 conj.) & \code{propext, Classical.choice, Quot.sound} \\
\midrule
\code{robustLoss\_eq\_closed\_form} & L204 & Prop.~\ref{prop:lemma1}(1) & Invoked by Conjunct~(1) \\
\code{robustRisk\_bounds} & L399 & Prop.~\ref{prop:lemma1}(2) & Invoked by \code{optRandAllSubsets\_\allowbreak eq\_\allowbreak optRand}, \code{mixROCP\_\allowbreak cond\_\allowbreak risk\_\allowbreak bound} \\
\code{pointwise\_group\_minimax} & L477 & Prop.~\ref{prop:lemma1}(3) & Invoked by Conjunct~(1) \\
\code{sublevelSet\_dominance} & L632 & Thm.~\ref{thm:sublevel-dom}(1) & Invoked by \code{optRandAllSubsets\_\allowbreak eq\_\allowbreak optRand} \\
\code{optRandAllSubsets\_eq\_optRand} & L1267 & Thm.~\ref{thm:sublevel-dom}(2) & Invoked by Conjunct~(1), \code{opdMixROCP\_main} \\
\code{convex\_separation\_open} & L824 & Lem.~\ref{lem:conv-sep} & Invoked by \code{strong\_duality} \\
\code{strong\_duality} & L1517 & Thm.~\ref{thm:strong-duality}(1) & Invoked by Conjunct~(1), \code{ogd\_\allowbreak regret\_\allowbreak and\_\allowbreak shortfall} \\
\code{slater\_dual\_bound} & L1850 & Thm.~\ref{thm:strong-duality}(2) & Invoked by Conjunct~(1), \code{ogd\_\allowbreak regret\_\allowbreak and\_\allowbreak shortfall} \\
\code{mixture\_padding\_sensitivity} & L1896 & Thm.~\ref{thm:strong-duality}(3) & Invoked by Conjunct~(1) \\
\code{weighted\_exchangeability\_coverage} & L2001 & Lem.~\ref{lem:orbit} & Invoked by \code{mixROCP\_exact\_coverage} \\
\code{mixROCP\_exact\_coverage} & L2396 & Thm.~\ref{thm:mix-cov} & Invoked by \code{opdMixROCP\_\allowbreak group\_\allowbreak label\_\allowbreak conditional\_\allowbreak coverage}, \code{opdMixROCP\_main} \\
\code{mixROCP\_cond\_risk\_bound} & L2713 & Prop.~\ref{prop:eta-hi-risk}(4) & Invoked by \code{opdMixROCP\_main} \\
\code{mixEtaHi\_concentration} & L3327 & Prop.~\ref{prop:eta-hi-conc} & Invoked by \code{opdMixROCP\_main} \\
\code{tv\_perturbation\_transfer} & L3727 & Lem.~\ref{lem:tv-transfer} & Invoked by \code{opdMixROCP\_main} \\
\code{pilot\_box\_concentration} & L4022 & Lem.~\ref{lem:pilot} & Invoked by \code{opdMixROCP\_main} \\
\code{ogd\_regret\_and\_shortfall} & L4378 & Lem.~\ref{lem:ogd} & Invoked by \code{opdMixROCP\_main} \\
\code{opdMixROCP\_\allowbreak group\_\allowbreak label\_\allowbreak conditional\_\allowbreak coverage} & L4888 & Cor.~\ref{thm:group-label-cov} & Invoked by Conjunct~(2) \\
\code{opdMixROCP\_main} & L4955 & Thm.~\ref{thm:opd-mix-main} & Invoked by Conjunct~(3) \\
\code{lpCal\_\allowbreak complementary\_\allowbreak slackness}, \code{lpCal\_\allowbreak fast\_\allowbreak path\_\allowbreak zero\_\allowbreak dual}, \code{lpCal\_\allowbreak group\_\allowbreak only\_\allowbreak is\_\allowbreak sublevel} & L5379--L5711 & Sec.~\ref{sec:lpcal} & Invoked by Conjunct~(4) \\
\code{witness\_\allowbreak rocp\_\allowbreak non\_\allowbreak nested}, \code{witness\_\allowbreak atomic\_\allowbreak det\_\allowbreak gap}, \code{witness\_\allowbreak signed\_\allowbreak weight\_\allowbreak breaks\_\allowbreak lpcal}, \code{witness\_\allowbreak alpha\_\allowbreak zero\_\allowbreak dual\_\allowbreak blowup}, \code{witness\_\allowbreak label\_\allowbreak non\_\allowbreak sublevel\_\allowbreak raw\_\allowbreak mix} & L5789--L6106 & Props.~\ref{prop:w2}--\ref{prop:w9b} & Invoked by Conjunct~(5) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Companion Computational Scripts}\label{subsec:ancillary}
Five Python exploration and adversarial-testing scripts are available for reproducibility in the companion repository \companionrepo: \code{scout.py} (580 lines), \code{explore.py} (1,124 lines), \code{explore\_\allowbreak deep.py} (581 lines), \code{hunt\_\allowbreak ce.py} (921 lines), and \code{verify\_\allowbreak ce.py} (409 lines, exact \code{fractions.\allowbreak Fraction} / LP / full-enumeration checker). All five compile cleanly under Python~3.14; none plays any logical role in the mathematical proofs of Sections~\ref{sec:pop-duality}--\ref{sec:witnesses} or in the Lean~4 kernel verification of \code{Proof.lean}.

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{scout.py}, \code{explore.py}, \code{explore\_\allowbreak deep.py}, \code{hunt\_\allowbreak ce.py}, and \code{verify\_\allowbreak ce.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; Remarks~\ref{rem:pointwise-vs-global}, \ref{rem:complexity}, \ref{rem:exp-tails}, and~\ref{rem:anc-diagnostics} and the other items listed as not formalized in Section~\ref{sec:lean} are not machine-checked. The author has read the manuscript and checked the Lean statement of Theorem~\ref{thm:opd-mix-main} against the paper. The author takes full responsibility for the content.

\end{document}